\documentclass[11pt,reqno]{amsart}

\usepackage[a4paper,hmargin=24mm,vmargin=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,array}
\usepackage{kpfonts}
\IfFileExists{infwarerr.sty}{\usepackage[hidelinks]{hyperref}}{\usepackage{url}}

\numberwithin{equation}{section}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{10pt plus 3pt minus 2pt}%
  \setlength{\belowdisplayskip}{10pt plus 3pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{6pt plus 2pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{8pt plus 2pt minus 1pt}%
}

\makeatletter
\def\@secnumfont{\bfseries}
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {22pt plus 4pt minus 3pt}%
  {8pt plus 2pt}%
  {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {14pt plus 3pt minus 2pt}%
  {5pt plus 1pt}%
  {\normalfont\normalsize\bfseries}}
\def\@listI{\leftmargin\leftmargini
  \parsep 3pt plus 1pt minus 0.5pt
  \topsep 5pt plus 2pt minus 1pt
  \itemsep 6pt plus 1.5pt minus 0.5pt}
\let\@listi\@listI
\@listi
\newcommand{\proofstep}[1]{%
  \if@inlabel\leavevmode\par\smallskip\else\par\medskip\fi
  \noindent\textbf{#1.}\par\nopagebreak\smallskip\noindent\ignorespaces}
\makeatother

\newtheoremstyle{plainbreak}%
  {12pt plus 3pt minus 2pt}
  {12pt plus 3pt minus 2pt}
  {\itshape}
  {}
  {\bfseries}
  {.}
  {\newline}
  {}

\newtheoremstyle{defbreak}%
  {12pt plus 3pt minus 2pt}
  {12pt plus 3pt minus 2pt}
  {\normalfont}
  {}
  {\bfseries}
  {.}
  {\newline}
  {}

\theoremstyle{plainbreak}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{defbreak}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\renewcommand{\proofname}{\textbf{Proof}}
\NewCommandCopy{\originalproof}{\proof}
\let\originalendproof\endproof
\renewenvironment{proof}[1][\proofname]
  {\originalproof[#1]\leavevmode\par\nobreak\ignorespaces}
  {\originalendproof}
\newcommand{\itemhead}[1]{\textup{\textbf{#1.}}\par\nopagebreak\smallskip\noindent\ignorespaces}
\newcommand{\subblock}[1]{\par\medskip\noindent\textbf{#1.}\par\nopagebreak\smallskip\noindent\ignorespaces}
\newcommand{\toptablerule}{\hline\noalign{\vskip 2pt}}
\newcommand{\midtablerule}{\noalign{\vskip 2pt}\hline\noalign{\vskip 2pt}}
\newcommand{\bottomtablerule}{\noalign{\vskip 2pt}\hline}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\cA}{\mathcal{A}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\om}{\omega}

\newcommand{\Ga}{\Gamma}

\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\title[Cyclotomic limits and integral $q$-Frobenius for hypergeometric systems]{%
Cyclotomic Limits and Integral $q$-Frobenius for Hypergeometric Systems with Complementary Parameters}

\author{Lucas Duchet-Annez}
\address{EPFL, Lausanne, Switzerland}
\email{hery.dannez@protonmail.com}
\urladdr{https://orcid.org/0009-0000-3038-308X}
\thanks{ORCID: \url{https://orcid.org/0009-0000-3038-308X}}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
We study Heine's $q$-hypergeometric equation with complementary rational parameters $h/D, 1-h/D$ and $q = s^D$, focusing first on the four elliptic families $D \in \{2,3,4,6\}$ and then extending to arbitrary denominators $D \ge 2$. Along a radial ray to a primitive $m$-th root of unity with $\gcd(m,D) = 1$, scaling the logarithmic column of the fundamental matrix by $[m]_q$ absorbs every pole and yields classical periods at $x^m$ with numerator $m^{-1}h \bmod D$.

For the four elliptic families, this cyclotomic factorization proves $p$-adic integrality of the $q$-Frobenius structure for every prime $p \nmid D$, recovers classical mirror-map integrality, clears the cusp transition poles globally on the open $p$-adic $q$-disk, and exhibits a commutation obstruction in a shared filtered frame. In the final section, the same mechanism forces a Frobenius permutation on $(\Z/D\Z)^\times/\{\pm 1\}$ for general $D \ge 2$ (yielding integral orbit systems of unbounded rank), and for $D \in \{3,4,6\}$ we identify the $q = 1$ specialization with the filtered crystalline realization of explicit elliptic curves over the $p$-adically completed punctured cusp.
\end{abstract}

\maketitle

\begingroup
\setlength{\parskip}{2pt}
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\clearpage
\section{Introduction}

\subsection{From Legendre periods to roots of unity}

Consider the Legendre family of elliptic curves $E_x \colon Y^2 = X(X-1)(X-x)$ over the base ring $\Z[1/2, x^{\pm 1}, (1-x)^{-1}]$. Near the cusp $x = 0$, its Picard--Fuchs equation
\[
  \theta^2 y = x\Bigl(\theta + \frac{1}{2}\Bigr)^2 y \qquad \Bigl(\theta = x\frac{d}{dx}\Bigr)
\]
is governed by two classical solutions: the regular period $f(x) = {}_2F_1(\frac{1}{2},\frac{1}{2};1;x)$ and its logarithmic companion $f(x)\log x + g(x)$, linked to the dual period near $x = 1$ by
\[
  f(x)\log x + g(x) = f(x)\log 16 - \pi f(1-x) \qquad (0 < x < 1).
\]
In the $p$-adic setting for an odd prime $p$, Dwork \cite{Dwork1969} equipped this differential equation with a Frobenius structure lifting $x \mapsto x^p$ whose cusp residue is governed by the very same integer $16$, now through its $p$-adic logarithm $\log_p 16$.

Motivated by Scholze's $q$-de Rham program \cite{Scholze2017} and prismatic cohomology \cite{BhattScholze2022}, Ryotaro Shirai \cite{Shirai2020} lifted Dwork's Frobenius structure for the Legendre family to an explicit integral $(\ph,\Ga)$-module over $\Z_p[[q-1]][[x]]$. His model replaces the Picard--Fuchs operator by Heine's $q$-difference equation
\begin{equation}\label{eq:intro-heine}
  (1 - \sigma_q)^2 y = x(1 - s\sigma_q)(1 - s^{D-1}\sigma_q)y \qquad (q = s^D,\ \sigma_q x = qx)
\end{equation}
at $D = 2$. The same equation \eqref{eq:intro-heine} uniformly $q$-deforms all four classical hypergeometric elliptic families, with parameters $(a,b;1) = (1/D, 1-1/D; 1)$ for $D \in \{2,3,4,6\}$ and modular cusp constants $C_D \in \{16, 27, 64, 432\}$ (Table~\ref{tab:four-families}).

Why should a complex limit at a root of unity tell us anything about $p$-adic integrality near $q=1$? The coefficients in $x$ have only cyclotomic denominators. Among these factors, only those vanishing at $1$ or at roots of $p$-power order can obstruct integrality. Theorems~\ref{thm:intro-A} and~\ref{thm:intro-B} show how the period calculation removes them. Theorems~\ref{thm:intro-C} and~\ref{thm:intro-D} ask how far the resulting Frobenius structures extend and when they commute.

\begin{table}[ht]
\centering
\small
\caption{The four hypergeometric elliptic families ($a = 1/D$, $b = 1 - 1/D$, $q = s^D$).}
\label{tab:four-families}
\begin{tabular}{cccccc}
\toptablerule
$D$ & $(a, b)$ & $C_D$ & $\kappa_D = 1 - 2ab$ & Admissible $m > 1$ & Classical level \\
\midtablerule
$2$ & $(1/2, 1/2)$ & $16 = 2^4$ & $1/2$ & $\gcd(m,2) = 1$ & $\Gamma_0(4)$ (Legendre) \\
$3$ & $(1/3, 2/3)$ & $27 = 3^3$ & $5/9$ & $\gcd(m,3) = 1$ & $\Gamma_0(3)$ \\
$4$ & $(1/4, 3/4)$ & $64 = 2^6$ & $5/8$ & $\gcd(m,2) = 1$ & $\Gamma_0(2)$ \\
$6$ & $(1/6, 5/6)$ & $432 = 2^4 3^3$ & $13/18$ & $\gcd(m,6) = 1$ & $\mathrm{SL}_2(\Z)$ \\
\bottomtablerule
\end{tabular}
\end{table}

\subsection{Statement of main results}

Sections~\ref{sec:systems}--\ref{sec:analytic-overlap} develop the theory in full detail for the four elliptic families $D \in \{2,3,4,6\}$, which are precisely the denominators for which every good prime preserves the unordered parameter pair $\{1/D, 1-1/D\}$. Section~\ref{sec:extensions} then extends the cyclotomic integrality mechanism to arbitrary denominators $D \ge 2$ via Frobenius orbits (Section~\ref{sec:orbits}) and identifies the $q = 1$ specialization with filtered crystalline cohomology for $D \in \{3,4,6\}$ (Section~\ref{sec:tate-comparison}).

On the open bidisk $|s|<1$, $|x|<1$, equation \eqref{eq:intro-heine} has a holomorphic fundamental matrix $M(s,x,L) = N(s,x) U(L)$ of determinant $(1-x)^{-1}$, where
\[
  U(t) = \begin{pmatrix} 1 & t \\ 0 & 1 \end{pmatrix}, \qquad \sigma_q L = L + q - 1.
\]
As $s \uparrow 1$ along the real axis, $N(s,x)$ converges to the classical period matrix $N_0(x)$ (Section~\ref{sec:systems}), built from the hypergeometric series $f(x)$ and its logarithmic companion $g(x)$. Throughout the paper, we set
\[
  f(x) = {}_2F_1(a,b;1;x), \qquad
  J_D(x) = \frac{g(x)}{f(x)} = \kappa_D x + O(x^2),
\]
and write
\[
  d_m = [m]_q = \frac{1 - q^m}{1 - q}, \qquad
  D_m = \diag(1, d_m).
\]

Our first theorem describes the exact complex radial limit of $M(s,x,L)$ at every root of unity on $|s| = 1$, separating the admissible orders $\gcd(m,D) = 1$ from the excluded branches $\gcd(m,D) > 1$.

\begin{maintheorem}[Cyclotomic factorization and curvature fixed line]\label{thm:intro-A}
Let $D \in \{2,3,4,6\}$, let $m > 1$ satisfy $\gcd(m,D) = 1$, and let $\xi$ be a primitive $m$-th root of unity with $\om = \xi^D$. There is an explicit truncated polynomial
\[
  R_m(\xi,x) = \sum_{\ell=0}^{j_0-1} A_\ell(\xi) x^\ell \qquad (\deg R_m = j_0 - 1 \le m - 2)
\]
(Theorem~\ref{thm:block-factorization}) such that, setting $v_m(\xi,x) = \bigl(R_m(\xi,x),\, \delta_\om R_m(\xi,x)\bigr)^t$:
\begin{enumerate}
  \item Along the radial path $s = r\xi$ ($r \uparrow 1$) with $L$ bounded,
  \[
    M(s,x,L) D_m \longrightarrow v_m(\xi,x)(1,0) N_0(x^m)
  \]
  locally uniformly on $|x| < 1$ (and coefficientwise as rational functions of $s$). By contrast, whenever $\gcd(m,D) > 1$, the regular coefficient $A_{m/\gcd(m,D)}(s)$ already has a double pole at $s = \xi$ (Proposition~\ref{prop:excluded-branches}).

  \item The $m$-step transport matrix $C_m(\xi,x) = A_D(\xi,\om^{m-1}x)\cdots A_D(\xi,x)$ is unipotent and generically non-identity ($\det C_m = 1$, $\tr C_m = 2$, $(C_m - I)^2 = 0$). Moreover, $v_m(\xi,x)$ never vanishes on $x^m \neq 1$, and spans the unique fixed line of $C_m(\xi,x)$ wherever $C_m(\xi,x) \neq I$ (Proposition~\ref{prop:curvature}).
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:intro-A} explains why the elementary divisor $D_p = \diag(1,[p]_q)$ must act on the \emph{right} of $M(s,x,L)$ (Remark~\ref{rem:left-vs-right}). For a prime $p \nmid D$ and a scalar shear $c = c(s)$ independent of $x$, define the normalized $q$-Frobenius ratio
\[
  \Phi_{p,c}(s,x) = \eps_p N(s,x) K_p(q,c) N(s^p, x^p)^{-1}, \qquad
  K_p(q,c) = \begin{pmatrix} 1 & d_p c \\ 0 & d_p \end{pmatrix},
\]
with $\eps_p = (-1)^{(p-1)/2}$ for the geometric Legendre model ($D=2$, $p$ odd) and $\eps_p = 1$ for normalized general $D$. Putting $Q_D(s,x) = G_D(s,x)/F_D(s,x)$, our second theorem turns the complex factorization of Theorem~\ref{thm:intro-A} into both a sharp pole law and an unconditional $p$-adic integrality theorem across all four families.

\begin{maintheorem}[Foreign-prime pole law, integral $q$-Frobenius structures, and mirror maps]\label{thm:intro-B}
Let $D \in \{2,3,4,6\}$ and let $p \nmid D$ be any prime (including $p = 2$ when $D = 3$).
\begin{enumerate}
  \item \itemhead{Foreign-prime pole law}
  At any admissible root $\xi$ of order $m > 1$ ($\gcd(m,D) = 1$) where $c$ is regular, the formal $x$-series $\Phi_{p,c}(s,x)$ is coefficientwise regular at $s = \xi$ if and only if $p \mid m$. When $p \nmid m$, there is an explicit simple pole of leading degree $m$ with nonzero residue $[p]_\om \kappa_D$, persisting for every horizontal cusp map invertible at $(\xi, 0)$ (Theorem~\ref{thm:foreign-pole}).

  \item \itemhead{Cyclotomic proof of $p$-adic integrality}
  Setting $u = q - 1$ and $s = (1+u)^{1/D} \in \Z_p[[u]]^\times$, we have unconditionally
  \[
    F_D(s,x) \in \Z_p[[u,x]]^\times, \qquad
    Q_D(s,x) - \frac{Q_D(s^p, x^p)}{[p]_q} \in \Z_p[[u,x]].
  \]
  Hence for every $c(q) \in \Z_p[[u]]$, the matrix $\Phi_{p,c}(s,x) \in M_2(\Z_p[[u,x]])$ defines an integral filtered $q$-Frobenius module commuting with $A_D(s,x) \in \GL_2(\Z_p[[u,x]])$. In Shirai's basis $J(x) = \left(\begin{smallmatrix} 0 & \;1-x \\ 1 & \;0 \end{smallmatrix}\right)$ it has determinant $[p]_q$, and its reduction modulo $[p]_q$ agrees coefficientwise with the radial boundary limit $\eps_p v_p(\xi,x)(1,0)$ (Theorem~\ref{thm:cyclotomic-integrality}).

  \item \itemhead{Classical mirror-map integrality}
  Specializing (2) to $q = 1$ gives
  \[
    p J_D(x) - J_D(x^p) \in p\Z_p[[x]] \qquad (p \nmid D).
  \]
  By Dieudonn\'e--Dwork induction, this yields a direct $q$-deformation proof that the four classical elliptic mirror maps satisfy $x\exp(J_D(x)) \in \Z[1/D][[x]]$ (Corollary~\ref{cor:mirror-maps}).
\end{enumerate}
\end{maintheorem}

At the cusp $x = 0$, Asakura--Hagihara's $p$-adic polygamma residue theorem \cite{AsakuraHagihara2026} determines the geometric shear $c_{p,0} = -(1-1/p)\log_p C_D$ for all four families and odd $p \nmid D$ (Proposition~\ref{prop:cusp-constants}), independently checked for $D = 2$ via the Tate nome $Q_{\mathrm{Tate}} = x^2/256 + O(x^3)$. Comparing the cusp expansion modulo $u^2$ then pins down the linear jet $c_1 = c_0/2$ (identifying a product-rule omission in \cite[pp.~27--28]{Shirai2020} for $D = 2$), while higher $u$-coefficients remain free within the isomorphism class (Proposition~\ref{prop:shirai-jet}).

Our third theorem contrasts formal multi-prime freedom at $q = 1$ against sharp obstructions at roots of unity and on global lattices.

\begin{maintheorem}[Commuting shears, cyclotomic defects, and lattice dichotomy]\label{thm:intro-C}
\textup{(Theorems~\ref{thm:formal-classification}, \ref{thm:lattice-dichotomy}, Propositions~\ref{thm:cyclotomic-defect}, \ref{prop:native-example}, and Corollary~\ref{cor:disjoint-vars}.)}
\begin{enumerate}
  \item \itemhead{Formal freedom at $q = 1$}
  Over a characteristic-zero field $K$, a pair $c_p, c_\ell \in K[[u]]$ satisfies the commutation relation
  \[
    K_p(q,c_p)K_\ell(q^p,c_\ell) = K_\ell(q,c_\ell)K_p(q^\ell,c_p)
  \]
  with geometric first-order jet $c_{j,0} = -(1 - 1/j)\gamma$ and $c_{j,1} = c_{j,0}/2$ ($j \in \{p,\ell\}$) if and only if $c_j(q) = h(q) - h(q^j)/d_j$ for a formal potential
  \[
    h(e^t) = (e^t-1)\sum_{\substack{k\ge -1 \\ k\neq 0}} H_k t^k \qquad (H_{-1} = -\gamma).
  \]

  \item \itemhead{Cyclotomic commutation defects}
  For distinct primes $p \neq \ell$, if $K_p$ and $K_\ell$ preserve the Hodge line with common nonzero $\gamma$ and are regular at $\zeta_p, \zeta_p^\ell, 1$, then
  \[
    K_p(\zeta_p) K_\ell(1) - K_\ell(\zeta_p) K_p(\zeta_p^\ell) = -(\ell-1)\gamma E_{12} \neq 0.
  \]
  The same defect $-(\ell-1)\gamma_\ell E_{12}$ persists even on separate variables $(q_p, q_\ell)$ on a shared rank-two filtered frame, evaluated at $(\zeta_p, 1)$. On a single variable, explicit rational commuting pairs $(c_p, c_\ell)$ exist that are regular at each prime's native root of unity (and singular at the foreign root).

  \item \itemhead{Lattice dichotomy}
  Over $B = \Q[s^{\pm 1}][[x]]$, the single formal lattice $\Lambda = N B^2 \subset \Q(s)[[x]]^2$ simultaneously removes all foreign poles of all zero-shear arrows $\Phi_{p,0}$. Conversely, no gauge in $\GL_2(\Frac B)$, no gauge with a common analytic denominator near $|s|=1$, and no gauge preserving the integral cusp frames at good primes can remove even a single prime's foreign poles.
\end{enumerate}
\end{maintheorem}

Our fourth theorem constructs the exact $p$-adic analytic bridge between the formal solution frame and the integral $q$-Frobenius module of Theorem~\ref{thm:intro-B}(2) uniformly for all four $D \in \{2,3,4,6\}$, locates its sharp pole wall at $\zeta_{p^k}$, and resolves that pole wall globally on $\{|u|_p < 1\}$.

\begin{maintheorem}[Unified $p$-adic analytic overlap, pole wall, and global disk modification]\label{thm:intro-D}
Let $D \in \{2,3,4,6\}$, let $p \nmid D$ be any prime, set $\gamma_p = \log_p C_D \neq 0$, and let $c_p \in \Z_p[[u]]$ be any integral shear with $c_{p,0} = -(1-1/p)\gamma_p$ and $c_{p,1} = c_{p,0}/2$.
\begin{enumerate}
  \item \itemhead{Convergent overlap on $W_p$}
  On the open polydisk $W_p = \{|u|_p < p^{-1/(p-1)},\, |x|_p < 1\}$, $N_D(s,x)$ converges normally (with sharp radius $1$ in $x$), and
  \[
    h_p(q) = -\gamma_p + \sum_{n\ge 0} \frac{u}{u_n} e(q^{p^n}), \qquad
    e(q) = c_p(q) + \gamma_p\Bigl(1 - \frac{1}{d_p}\Bigr), \qquad u_n = q^{p^n} - 1,
  \]
  converges analytically on $|u|_p < p^{-1/(p-1)}$. Moreover, $T_p(s,x) = N_D(s,x) U(h_p(q))$ is invertible on $W_p$ and satisfies
  \[
    \Phi_{p,c_p} \psi_p(T_p) = T_p \eps_p D_p, \qquad
    A_D(s,x) T_p(s,x) = T_p(s,qx) U(q-1)
  \]
  (Theorem~\ref{thm:analytic-overlap}).

  \item \itemhead{Unavoidable pole wall}
  Iterating $h_p(q) = c_p(q) + h_p(q^p)/d_p$ continues $h_p$ meromorphically to $\{|u|_p < 1\}$ with simple poles at every primitive $p^k$-th root of unity ($k \ge 1$). No invertible analytic cusp transition, even without assuming upper-unipotence, can cross $q = \zeta_p$ (Theorem~\ref{thm:pole-wall}).

  \item \itemhead{Global resolution via $w(q) = (\log_p q)/(q-1)$}
  The cleared matrix
  \[
    B_p(q) = U(h_p(q))\diag\bigl(1, w(q)\bigr)
  \]
  is rigid-analytic on all of $\{|u|_p < 1\}$ with $\det B_p(q) = w(q)$ and satisfies
  \[
    K_p(q, c_p) B_p(q^p) = B_p(q) F, \qquad F = \diag(1,p).
  \]
  At every primitive $p^k$-th root $\zeta$, $\ker B_p(\zeta) = F^k L$ for the Kummer/Hodge line $L = \langle (\gamma_p, 1)^t \rangle$, and $B_p(q)F^k$ identifies the Rees-modified lattice at $q = \zeta$ isomorphically with the regular target lattice (Theorem~\ref{thm:global-clearing}).
\end{enumerate}
\end{maintheorem}

\subsection{Relation to prior work and scope}

\subblock{Classical $q$-hypergeometric and $p$-adic $q$-difference theory}
Heine's ${}_2\phi_1$ series is classical \cite{GasperRahman2004}; local analytic and Galois-theoretic classifications of logarithmic $q$-difference systems are due to Sauloy \cite{Sauloy2000} and Roques \cite{Roques2008}, while $p$-adic $q$-difference equations with $q$-curvatures and weak Frobenius structures are developed by Di Vizio \cite{DiVizio2002,DiVizio2004}. Root-of-unity dissections of $q$-hypergeometric sums appear prominently in $q$-supercongruences \cite{GuoZudilin2019}. Theorem~\ref{thm:intro-A} treats the \emph{full rank-two logarithmic fundamental matrix} $M(s,x,L)$ uniformly across $D \in \{2,3,4,6\}$, identifying the exact $[m]_q$-absorption, Hasse-polynomial lift, and curvature fixed line.

\subblock{Shirai's Legendre $(\ph,\Ga)$-module and our generalization}
Shirai \cite{Shirai2020} used Dwork congruences for the Legendre family at odd primes and proved a crystalline comparison. Our cyclotomic argument extends integrality to all four families and recovers the mirror-map result of \cite{KrattenthalerRivoal2010}. For $D=3,4,6$, Theorem~\ref{thm:tate-comparison} identifies the specialization at $q=1$ with geometric crystalline Frobenius on the completed punctured cusp. Section~\ref{sec:shirai-jet} discusses a product-rule term in version~1 of \cite[pp.~27--28]{Shirai2020}. This observation is not an author-confirmed erratum.

\subblock{Cusp residues}
Proposition~\ref{prop:cusp-constants} ($c_{p,0} = -(1-1/p)\log_p C_D$) applies Asakura--Hagihara's $p$-adic polygamma residue theorem \cite[Theorem~4.9]{AsakuraHagihara2026} (building on Kedlaya \cite{Kedlaya2022} and Dwork \cite{Dwork1969}), paired with the real digamma constants $\log C_D$ \cite[15.8.10]{DLMF}.

\subblock{Habiro cohomology and analytic stacks}
Wagner's $q$-Hodge complexes \cite{Wagner2025}, the Habiro ring of a number field \cite{GSWZ2024}, and Ansch\"utz--Le Bras--Rodr\'iguez Camargo--Scholze's rational analytic prismatization \cite{ALRCS2026} provide the conceptual backdrop. Appendix~\ref{sec:stack-constraints} examines the obstacles to gluing the local constructions. We claim no comparison theorem with Wagner's relative $q$-Hodge direct images, nor do we construct an intrinsic global absolute shtuka over $\overline{\Spec\Z}$.

\newpage

\begin{table}[!ht]
\centering
\small
\caption{Summary of notation.}
\label{tab:notation}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}p{11.0cm}}
\toptablerule
Symbol & Meaning \\
\midtablerule
$D \in \{2,3,4,6\}$, $a,b$ & Family index, with $a = 1/D$ and $b = 1 - 1/D$ \\
$s$, $q = s^D$, $u = q-1$ & $D$-th root parameter, $q$-parameter, and shifted parameter \\
$\sigma_q$, $\delta_q$, $\theta$ & Shift $\sigma_q(x) = qx$, divided difference $(\sigma_q-1)/(q-1)$, Euler operator $x\,d/dx$ \\
$[n]_q$, $d_m$, $u_n$ & $q$-integer $(1-q^n)/(1-q)$, $d_m = [m]_q$, and $u_n = q^{p^n}-1$ \\
$U(t)$, $D_m$, $K_p(q,c)$ & $\left(\begin{smallmatrix} 1 & \;t \\ 0 & \;1 \end{smallmatrix}\right)$, $\diag(1,d_m)$, and $\left(\begin{smallmatrix} 1 & \;d_p c \\ 0 & \;d_p \end{smallmatrix}\right)$ \\
$E_{12}$, $\log_p$ & Elementary matrix $\left(\begin{smallmatrix} 0 & \;1 \\ 0 & \;0 \end{smallmatrix}\right)$; Iwasawa $p$-adic logarithm ($\log_p p = 0$) \\
$M(s,x,L)$, $N$, $N_0$ & Fundamental matrix $N U(L)$, log-free part $N_D(s,x)$, classical limit $N_0(y)$ \\
$Q_D$, $J_D$, $C_D$, $\kappa_D$ & $G_D/F_D$, $g/f$, cusp constants $(16,27,64,432)$, leading $J_D$ coeff.\ $1 - 2ab$ \\
\bottomtablerule
\end{tabular}
\end{table}

\section{The Four $q$-Hypergeometric Systems and Archimedean Limits}\label{sec:systems}

We place all four hypergeometric elliptic families $D \in \{2,3,4,6\}$ on a uniform footing, construct the holomorphic fundamental matrix $M(s,x,L) = N(s,x)U(L)$ on the complex open bidisk, and verify its classical $s \uparrow 1$ specialization to the period matrix and real cusp constants $\log C_D$.

\subsection{Unified difference equations and transport matrices}

For $D \in \{2,3,4,6\}$, let $q = s^D$ and consider Heine's second-order $q$-difference equation \eqref{eq:intro-heine}:
\[
  (1 - \sigma_q)^2 y = x(1 - s\sigma_q)(1 - s^{D-1}\sigma_q)y.
\]
Substituting $\sigma_q = 1 + (q-1)\delta_q$ and using $s \cdot s^{D-1} = q$, the $(q-1)^2\delta_q^2 y$ terms combine to yield the divided equation
\begin{equation}\label{eq:divided-heine}
  (1 - qx)\delta_q^2 y = x\bigl(\alpha_D(s) y + \eta_D(s)\delta_q y\bigr),
\end{equation}
where
\[
  \alpha_D(s) = \frac{(1-s)(1-s^{D-1})}{(1-q)^2}, \qquad
  \eta_D(s) = \frac{2q - s - s^{D-1}}{q-1}.
\]
Both coefficients are regular at $s = 1$, with $\alpha_D(1) = \frac{D-1}{D^2} = ab$ and $\eta_D(1) = 1$. Hence at $s = 1$, \eqref{eq:divided-heine} specializes smoothly to the classical Picard--Fuchs equation
\begin{equation}\label{eq:classical-pf}
  (1-x)\theta^2 y = x(ab\, y + \theta y), \qquad \text{equivalently}\quad \theta^2 y = x(\theta+a)(\theta+b)y.
\end{equation}
For Legendre ($D = 2$, $q = s^2$), writing $c_s = (1+s)^{-1}$ gives $\alpha_2(s) = c_s^2$ and $\eta_2(s) = 2sc_s$, recovering $(1-qx)\delta_q^2 y = x(c_s^2 y + 2sc_s\delta_q y)$ and at $s = 1$ the classical equation $x(1-x)y'' + (1-2x)y' - \frac{1}{4}y = 0$.

In column-vector coordinates $v = (y, \delta_q y)^t$, the shift relation $\sigma_q v = A_D(s,x) v$ is governed by the transport matrix
\begin{equation}\label{eq:transport-matrix}
  A_D(s,x) = \begin{pmatrix}
    1 & q - 1 \\[6pt]
    \dfrac{(q-1)\alpha_D(s) x}{1-qx} & \dfrac{1 + (q - s - s^{D-1})x}{1-qx}
  \end{pmatrix}.
\end{equation}
Using $(q-1)^2\alpha_D(s) = (1-s)(1-s^{D-1}) = 1 - s - s^{D-1} + q$, a direct expansion yields
\begin{equation}\label{eq:det-A}
  \det A_D(s,x) = \frac{1-x}{1-qx}
\end{equation}
uniformly for all four values of $D$.

\subsection{Fundamental matrix on the open bidisk}

For $n \ge 0$, define rational functions $A_n(s), B_n(s) \in \Q(s)$ by $A_0(s) = 1$, $B_0(s) = 0$, and for $n \ge 1$,
\begin{equation}\label{eq:An-Bn}
\begin{aligned}
  A_n(s) &= \prod_{j=1}^n \frac{(1 - s^{D(j-1)+1})(1 - s^{Dj-1})}{(1 - s^{Dj})^2}, \\[4pt]
  B_n(s) &= (q-1)\sum_{j=1}^n \bigl(2W_{Dj} - W_{D(j-1)+1} - W_{Dj-1}\bigr),
\end{aligned}
\end{equation}
where $W_i = s^i/(1 - s^i)$. Set
\[
  F_D(s,x) = \sum_{n=0}^\infty A_n(s) x^n = {}_2\phi_1(s, s^{D-1}; q; q, x), \qquad
  G_D(s,x) = \sum_{n=0}^\infty A_n(s) B_n(s) x^n,
\]
and suppress the subscript $D$ when $D$ is fixed.

Introduce a formal logarithm variable $L$ satisfying $\sigma_q L = L + q - 1$ (on logarithmic covers of $0 < |x| < 1$ with $0 < |s| < 1$, one may take $L = (q-1)\log x / \log q$ with lifted shift $\log x \mapsto \log x + \log q$), and set $H(s,x,L) = F(s,x)L + G(s,x)$. Using the $q$-Leibniz rule $\delta_q(FL) = L\delta_q F + \sigma_q F$, define
\begin{equation}\label{eq:M-and-N}
  M(s,x,L) = \begin{pmatrix} F & H \\[3pt] \delta_q F & \delta_q H \end{pmatrix} = N(s,x) U(L), \qquad
  N(s,x) = \begin{pmatrix} F & G \\[3pt] \delta_q F & \delta_q G + \sigma_q F \end{pmatrix}.
\end{equation}

\begin{proposition}\label{prop:bidisk-fundamental}
For each $D \in \{2,3,4,6\}$, the series $F(s,x)$ and $G(s,x)$ converge normally on compact subsets of the open bidisk $\{|s| < 1,\, |x| < 1\}$, and $M(s,x,L)$ satisfies
\begin{equation}\label{eq:M-functional}
  M(s, qx, L + q - 1) = A_D(s,x) M(s,x,L), \qquad
  \det N(s,x) = \det M(s,x,L) = \frac{1}{1-x}.
\end{equation}
The same identities hold formally in $\Q(s)[[x]]$ with $L$ adjoined.
\end{proposition}

\begin{proof}
\proofstep{Step 1 (Convergence)}
For $|s| \le r < 1$, the convergent infinite product
\[
  \prod_{j=1}^\infty \frac{(1 + r^{D(j-1)+1})(1 + r^{Dj-1})}{(1 - r^{Dj})^2}
\]
uniformly bounds $|A_n(s)|$, while $|W_i| \le r^i/(1-r)$ gives a geometric majorant for $|B_n(s)|$. Hence $F$, $G$, and their $\delta_q$-derivatives converge normally on compact subdisks of $\{|s|<1,\, |x|<1\}$.

\proofstep{Step 2 (Frobenius-method proof for $H$)}
Introduce an auxiliary variable $z$ and a symbol $e_z$ with $\sigma_q e_z = z e_z$ and $e_1 = 1$, and form
\[
  y_z(s,x) = e_z \sum_{n=0}^\infty \left(\prod_{j=1}^n \frac{(1 - z s^{D(j-1)+1})(1 - z s^{Dj-1})}{(1 - z s^{Dj})^2}\right) x^n.
\]
Substituting $y_z$ into \eqref{eq:intro-heine} leaves only the $n=0$ term $(1-z)^2 e_z$, which vanishes to order $2$ at $z = 1$. Applying $(q-1)z\partial_z$ at $z = 1$ therefore produces a solution of \eqref{eq:intro-heine}: the derivative of $e_z$ shifts by $q-1$ and matches $L$, while the logarithmic derivative of the $n$-th coefficient equals $B_n(s)$. Thus $H = FL + G$ solves \eqref{eq:intro-heine}, proving the first identity in \eqref{eq:M-functional}.

\proofstep{Step 3 (Wronskian)}
Since $\det M = \det N$ is independent of $L$, \eqref{eq:det-A} and \eqref{eq:M-functional} imply that $(1-x)\det N(s,x)$ is invariant under $x \mapsto qx$. Because $q^n \neq 1$ for $n \ge 1$ on $0 < |s| < 1$ (and in $\Q(s)$), all positive $x$-coefficients vanish. Evaluating at $x = 0$ gives $N(s,0) = I$, so $\det N(s,x) = (1-x)^{-1}$.
\end{proof}

\subsection{The classical limit $s \uparrow 1$ and real period constants}

Define the classical hypergeometric coefficients
\begin{equation}\label{eq:uk-vk}
  u_k = \frac{(a)_k (b)_k}{(k!)^2}, \qquad
  v_k = \sum_{i=0}^{k-1}\left(\frac{1}{i+a} + \frac{1}{i+b} - \frac{2}{i+1}\right),
\end{equation}
and define the two series
\[
  f(y) = \sum_{k\ge 0} u_k y^k = {}_2F_1(a,b;1;y), \qquad
  g(y) = \sum_{k\ge 0} u_k v_k y^k.
\]
The classical fundamental matrix is
\[
  N_0(y) = \begin{pmatrix} f(y) & g(y) \\ \theta f(y) & \theta g(y) + f(y) \end{pmatrix}, \qquad \det N_0(y) = \frac{1}{1-y}.
\]
The classical coefficients $u_k$ admit the well-known multinomial expressions
\begin{equation}\label{eq:multinomial-uk}
  u_k = \begin{cases}
    \dfrac{(2k)!^2}{(k!)^4\, 16^k} & (D=2), \\[6pt]
    \dfrac{(3k)!}{(k!)^3\, 27^k} & (D=3),
  \end{cases}
  \qquad
  u_k = \begin{cases}
    \dfrac{(4k)!}{(k!)^2 (2k)!\, 64^k} & (D=4), \\[6pt]
    \dfrac{(6k)!}{k!(2k)!(3k)!\, 432^k} & (D=6).
  \end{cases}
\end{equation}
The quotient $J_D(y) := g(y)/f(y)$ starts with $\kappa_D y + O(y^2)$, where
\begin{equation}\label{eq:kappa-D}
  \kappa_D := u_1 v_1 = ab\Bigl(\frac{1}{a} + \frac{1}{b} - 2\Bigr) = 1 - 2ab = 1 - \frac{2(D-1)}{D^2} \neq 0,
\end{equation}
giving the values $\frac{1}{2}, \frac{5}{9}, \frac{5}{8}, \frac{13}{18}$ recorded in Table~\ref{tab:four-families}.

\begin{proposition}\label{prop:real-limit}
As $s\uparrow 1$ along the real axis, the limits
\[
 N(s,x)\longrightarrow N_0(x), \qquad M(s,x,L)\longrightarrow N_0(x)U(\log x)
\]
hold locally uniformly. The first holds on $|x|<1$, the second on any domain in $0<|x|<1$ with a fixed branch of $\log x$. For $0<x<1$,
\begin{equation}\label{eq:zero-balanced}
  f(x)\log x + g(x) = f(x)\log C_D - \frac{\pi}{\sin(\pi/D)} f(1-x),
\end{equation}
with $(C_2, C_3, C_4, C_6) = (16, 27, 64, 432)$.
\end{proposition}

\begin{proof}
\proofstep{Step 1 (Real radial limit)}
For real $0 < s < 1$, each factor of $A_n(s)$ lies in $(0,1]$ since $D(j-1)+1 < Dj$ and $Dj-1 < Dj$. Using $s^i/(1-s^i) \le 1/(i(1-s))$ and $1-q = (1-s)[D]_s \le D(1-s)$, we obtain the uniform majorants
\[
  0 < A_n(s) \le 1, \qquad
  |B_n(s)| \le 4D \sum_{j=1}^n \frac{1}{j}, \qquad
  |[n]_q| \le n.
\]
Dominated convergence on $|x| \le \rho < 1$ gives $N(s,x) \to N_0(x)$ term by term.

\proofstep{Step 2 (Zero-balanced continuation constant)}
For \eqref{eq:zero-balanced}, the zero-balanced continuation formula \cite[15.8.10]{DLMF} expresses ${}_2F_1(a,b;1;1-x)$ in terms of $f(x)\log x + g(x)$, with constant $2\psi(1) - \psi(a) - \psi(b)$ and reflection factor
\[
  \Ga(a)\Ga(b) = \frac{\pi}{\sin(\pi/D)}.
\]
By Gauss's digamma multiplication formula,
\[
  S_N^{\mathrm{arch}} := \sum_{j=1}^{N-1}\bigl(\psi(1) - \psi(j/N)\bigr) = N\log N.
\]
Inclusion-exclusion over primitive fractions yields
\begin{align*}
  2S_2^{\mathrm{arch}} &= \log 16 \quad (D=2), &
  S_3^{\mathrm{arch}} &= \log 27 \quad (D=3), \\
  S_4^{\mathrm{arch}} - S_2^{\mathrm{arch}} &= \log 64 \quad (D=4), &
  S_6^{\mathrm{arch}} - S_3^{\mathrm{arch}} - S_2^{\mathrm{arch}} &= \log 432 \quad (D=6). \qedhere
\end{align*}
\end{proof}

\begin{remark}[Legendre period matrix]\label{rem:legendre-periods}
When $D = 2$, integrating $\om = dX/(2Y)$ and $\nabla_\theta \om$ on $E_x \colon Y^2 = X(X-1)(X-x)$ around the cuts $[0,x]$ and $[x,1]$ produces the classical period matrix \cite[19.5.1]{DLMF}
\begin{equation}\label{eq:P-infty}
  P_\infty(x) = \begin{pmatrix}
    \pi f(x) & i\pi f(1-x) \\
    \theta(\pi f(x)) & \theta(i\pi f(1-x))
  \end{pmatrix}
  = \lim_{s \uparrow 1} M(s,x,L) \begin{pmatrix} \pi & i\log 16 \\ 0 & -i \end{pmatrix},
\end{equation}
of determinant $-i\pi/(1-x)$ (multiplying the second row by $-2(1-x)$ normalizes it to $2\pi i$, the Legendre relation).
\end{remark}

\section{Cyclotomic Boundary Factorization and $[m]_q$-Absorption}\label{sec:cyclotomic-boundary}

We now move from the real point $s = 1$ to an arbitrary root of unity $\xi$ of order $m > 1$ on the unit circle. While the logarithmic column $G(s,x)$ blows up like $d_m^{-1}$ along the radial ray $s = r\xi$, right-multiplication by $D_m = \diag(1, d_m)$ cancels every pole uniformly in $x$ and reveals a rank-one factorization whose column vector is a cyclotomic lift of the Hasse polynomial. This theorem will also serve as the analytic engine for our $p$-adic integrality theorem in Section~\ref{sec:frobenius-cusps}.

\subsection{Block factorization and $[m]_q$-absorption}

\begin{theorem}\label{thm:block-factorization}
Let $D \in \{2,3,4,6\}$, let $m > 1$ satisfy $\gcd(m,D) = 1$, and let $\xi$ be a primitive $m$-th root of unity with $\om = \xi^D$. Let $t \in \{1,\dots,D-1\}$ be the unique residue with $tm \equiv 1 \pmod D$, and set
\[
  j_0 = \min\left(\frac{tm + D - 1}{D},\; \frac{(D-t)m + 1}{D}\right).
\]
Then $1 \le j_0 \le m - 1$, the coefficients $A_\ell(\xi)$ are finite for $0 \le \ell \le m-1$ and vanish for $j_0 \le \ell \le m-1$, and the polynomial
\[
  R_m(\xi, x) = \sum_{\ell=0}^{j_0-1} A_\ell(\xi) x^\ell
\]
has degree $j_0 - 1 \le m - 2$. Writing $v_m(\xi,x) = \bigl(R_m(\xi,x),\, \delta_\om R_m(\xi,x)\bigr)^t$ and $T_m(\xi,x) = v_m(\xi,x)(1,0)$, along the radial path $s = r\xi$ ($r \uparrow 1$) we have locally uniformly on $|x| < 1$:
\begin{equation}\label{eq:FG-limit}
  \bigl(F(s,x),\, d_m G(s,x)\bigr) \longrightarrow R_m(\xi,x)\bigl(f(x^m),\, g(x^m)\bigr),
\end{equation}
and for any $L$ bounded along the path,
\begin{equation}\label{eq:MDm-limit}
  M(s,x,L) D_m \longrightarrow v_m(\xi,x)\bigl(f(x^m),\, g(x^m)\bigr) = T_m(\xi,x) N_0(x^m).
\end{equation}
More generally, if $d_m L \to u_0$, then $M(s,x,L) D_m \to T_m(\xi,x) N_0(x^m) U(u_0)$. The same identities hold coefficientwise in $x$ as limits of rational functions of $s$ at $s = \xi$.
\end{theorem}

\begin{proof}
\proofstep{Step 1 (Degree bound)}
Since $1 \le t \le D-1$, we have $\min(t, D-t) \le D/2$. If $t \le D/2$, then
\[
  \frac{tm + D - 1}{D} \le \frac{m}{2} + 1 - \frac{1}{D} < m \qquad (m \ge 2);
\]
if instead $D - t \le D/2$, then $\frac{(D-t)m + 1}{D} \le \frac{m}{2} + \frac{1}{D} < m$ for all $m \ge 2$. Since $tm \ge 2$ and $(D-t)m \ge 2$, we obtain $1 \le j_0 \le m - 1$.

\proofstep{Step 2 (Coefficientwise limit of $A_n$)}
Write $n = km + \ell$ with $k \ge 0$ and $0 \le \ell < m$. In \eqref{eq:An-Bn}, the denominator exponent $Dj$ is divisible by $m$ precisely at $j = im$ ($1 \le i \le k$). Because $\gcd(m,D) = 1$, within each complete block $im - m < j \le im$ the numerator exponents $D(j-1)+1$ and $Dj-1$ each run through a complete residue system modulo $m$, hitting multiples of $m$ uniquely at
\[
  D(j-1) + 1 = (i-1)Dm + tm, \qquad Dj - 1 = (i-1)Dm + (D-t)m.
\]
The nonzero residues modulo $m$ match with equal multiplicities between numerator and denominator in each complete block and cancel as $r \uparrow 1$, while the zero-phase factors of block $i$ converge to
\[
  \lim_{r\uparrow 1} \frac{(1 - r^{((i-1)D + t)m})(1 - r^{((i-1)D + D - t)m})}{(1 - r^{iDm})^2}
  = \frac{(i - 1 + t/D)(i - 1 + 1 - t/D)}{i^2}.
\]
Because $D \in \{2,3,4,6\}$, we have $(\Z/D\Z)^\times = \{\pm 1\}$, so $\{t/D,\, 1-t/D\} = \{a,b\}$; multiplying over $1 \le i \le k$ produces $u_k$.

In the final incomplete block $km < j \le km + \ell$, no denominator vanishes at $s = \xi$, whereas a numerator factor first vanishes when $j - km = j_0$. Thus for $\ell < j_0$ the incomplete block tends to $A_\ell(\xi)$, while for $j_0 \le \ell < m$ it contributes at least one factor $O(1-r)$ (two when $D=2$), giving
\[
  \lim_{r\uparrow 1} A_{km+\ell}(r\xi) = u_k A_\ell(\xi) \qquad \text{with } A_\ell(\xi) = 0 \text{ for } \ell \ge j_0.
\]

\proofstep{Step 3 (Coefficientwise limit of $d_m B_n$)}
Since $d_m(q-1) = q^m - 1 = -(1 - r^{Dm})$, each summand of $d_m B_n(r\xi)$ has the form $\pm(1 - r^{Dm}) s^u/(1 - s^u)$. For $m \nmid u$ the denominator stays bounded away from $0$ and the summand vanishes as $r \uparrow 1$. For $m \mid u$, we have $(1 - r^{Dm})r^u/(1 - r^u) \to Dm/u$. Summing over the zero-phase exponents in blocks $1 \le i \le k$ yields
\begin{align*}
  \sum_{i=1}^k \left(\frac{Dm}{((i-1)D + t)m} + \frac{Dm}{((i-1)D + D - t)m} - \frac{2Dm}{iDm}\right)
  &= \sum_{i=1}^k \left(\frac{1}{i-1+a} + \frac{1}{i-1+b} - \frac{2}{i}\right) \\
  &= v_k.
\end{align*}
In the incomplete block, no zero-phase term occurs if $\ell < j_0$ (so $d_m B_{km+\ell}(r\xi) \to v_k$). For $\ell \ge j_0$, at most two extra zero-phase terms occur, leaving $d_m B_{km+\ell}(r\xi)$ bounded so that multiplication by $A_{km+\ell}(r\xi) = O(1-r)$ gives $0 = u_k v_k A_\ell(\xi)$.

\proofstep{Step 4 (Uniform domination and divided row)}
In each complete block $i$, comparing every nonzero-phase factor $1 - r^u\xi^u$ to its value at radius $r^{iDm}$ incurs a logarithmic modulus error bounded by $C'_{D,m} r^{(i-1)Dm}(1 - r^{Dm})$, since $u \mapsto \log|1 - u\xi^c|$ has bounded derivative on $[0,1]$ for $m \nmid c$. Summing over $i \ge 1$ bounds the total log error by $C'_{D,m}$ uniformly in $k$ and $r$.

Since each zero-phase ratio is at most $1$ and the incomplete block is bounded, we obtain the uniform majorants
\[
  |A_n(r\xi)| \le C_{D,m}, \qquad
  |d_m B_n(r\xi)| \le C''_{D,m}(1+n), \qquad
  |[n]_q| \le \frac{2}{|1 - r^D\om|},
\]
using $r^u/(1-r^u) \le 1/(u(1-r))$ on zero-phase summands and $\om \neq 1$. Dominated convergence on $|x| \le \rho < 1$ yields \eqref{eq:FG-limit} together with convergence of $\delta_q F$ and $d_m\delta_q G$.

Finally, because $\om^m = 1$, we have $[km+\ell]_\om = [\ell]_\om$: no derivatives of $f(x^m)$ or $g(x^m)$ survive in the divided row, and $d_m \sigma_q F \to 0$. Hence
\[
  N(r\xi, x) D_m \longrightarrow
  \begin{pmatrix}
    R_m(\xi,x) f(x^m) & R_m(\xi,x) g(x^m) \\[3pt]
    (\delta_\om R_m)(\xi,x) f(x^m) & (\delta_\om R_m)(\xi,x) g(x^m)
  \end{pmatrix}
  = v_m(\xi,x)(1,0) N_0(x^m).
\]
Multiplying on the right by $D_m^{-1} U(L) D_m = U(d_m L)$ gives \eqref{eq:MDm-limit} and the case $d_m L \to u_0$. Since each $x$-coefficient is a rational function of $s$ with a finite radial limit at $\xi$, its pole at $\xi$ is removable, yielding the formal coefficientwise identity.
\end{proof}

\begin{example}[Legendre at $m = 3$ and the mod-$p$ Hasse polynomial]\label{ex:legendre-m3}
Take $D = 2$ and $m = 3$, with $\xi^3 = 1$, $\xi \neq 1$, and $\om = \xi^2$. Here $j_0 = 2$ and $1 + \xi = -\xi^2$, so
\[
  A_1(\xi) = \left(\frac{1-\xi}{1-\xi^2}\right)^2 = \frac{1}{(1+\xi)^2} = \frac{1}{\xi^4} = \xi^2,
  \qquad R_3(\xi, x) = 1 + \xi^2 x.
\]
Its divided difference is $\delta_\om R_3(\xi,x) = \bigl((1 + \xi^2\om x) - (1 + \xi^2 x)\bigr)/(\om - 1) = \xi^2 x$, giving the boundary column
\[
  v_3(\xi, x) = \begin{pmatrix} 1 + \xi^2 x \\ \xi^2 x \end{pmatrix},
  \qquad F(r\xi, x) \longrightarrow (1 + \xi^2 x)\, f(x^3),
  \qquad [3]_q G(r\xi, x) \longrightarrow (1 + \xi^2 x)\, g(x^3).
\]
More generally, for $D = 2$ and any odd prime $p$, in the cyclotomic ring $\Z_p[\xi]$ we have $(1 - \xi^{2j-1})/(1 - \xi^{2j}) \equiv (2j-1)/(2j) \pmod{1-\xi}$ for $1 \le j \le (p-1)/2$. Consequently,
\[
  R_p(\xi, x) \equiv \sum_{\ell=0}^{(p-1)/2} \frac{\binom{2\ell}{\ell}^2}{16^\ell} x^\ell
  \equiv \sum_{\ell=0}^{(p-1)/2} \binom{(p-1)/2}{\ell}^2 x^\ell \pmod{1-\xi},
\]
so $R_p(\xi, x)$ is a cyclotomic $q$-lift of the classical Deuring--Igusa Hasse polynomial of the Legendre family in $\F_p[x]$.
\end{example}

\begin{remark}[Right vs.\ left scaling and divergence of the second period]\label{rem:left-vs-right}
Left-multiplication $D_m M(s,x,L)$ has the same determinant $d_m/(1-x)$ as $M(s,x,L)D_m$, yet leaves the upper-right entry $H(s,x,L)$ unscaled. For $D = 2$ and an odd prime $p$, the degree-$p$ coefficient of $G(s,x)$ satisfies
\[
  \lim_{r\uparrow 1} (1-r) A_p(r\xi) B_p(r\xi) = -\frac{\xi^2 - 1}{4p} \neq 0,
\]
since $A_p(\xi) = \frac{1}{4}$, $d_p B_p(r\xi) \to 2$, and $d_p(r\xi) \sim 2p(1-r)/(1-\xi^2)$. Thus the unregularized second column fails to extend even coefficientwise to $s = \xi$, and adding any bounded multiple of $F$ cannot cancel this residue.
\end{remark}

\subsection{Excluded branches when $\gcd(m,D) > 1$}

Theorem~\ref{thm:block-factorization} requires $\gcd(m,D) = 1$, and that hypothesis is sharp:

\begin{proposition}\label{prop:excluded-branches}
Let $D \in \{2,3,4,6\}$ and let $\xi$ be a primitive $m$-th root of unity with $g_0 = \gcd(m,D) > 1$. Set $h = m/g_0$. Then the regular coefficient $A_h(s)$ has a double pole at $s = \xi$.
\end{proposition}

\begin{proof}
At $s = \xi$, $q = s^D$ has order $h = m/g_0$, so the denominator factor $(1 - s^{Dj})^2$ in \eqref{eq:An-Bn} first vanishes at $j = h$ (with order $2$). Meanwhile, neither numerator exponent $D(j-1)+1$ nor $Dj-1$ is divisible by $g_0 > 1$, hence neither is divisible by $m$. Thus no numerator factor cancels the double zero at $j = h$.
\end{proof}

\subsection{Unipotent $m$-step curvature and its fixed line}

\begin{proposition}\label{prop:curvature}
Let $D \in \{2,3,4,6\}$, let $m > 1$ satisfy $\gcd(m,D) = 1$, let $\xi$ have order $m$, and put $\om = \xi^D$. Away from $x^m = 1$, define the $m$-step transport (curvature) matrix
\[
  C_m(\xi, x) = A_D(\xi, \om^{m-1}x) A_D(\xi, \om^{m-2}x) \cdots A_D(\xi, x).
\]
Then:
\begin{enumerate}
  \item $\det C_m(\xi,x) = 1$, $\tr C_m(\xi,x) = 2$, $(C_m(\xi,x) - I)^2 = 0$, and $C_m(\xi,x) \neq I$ generically (at $x = 0$, $C_m(\xi,0) = U(m(\om - 1))$).
  \item At $s=\xi$, the polynomial $R_m(\xi,x)$ from Theorem~\ref{thm:block-factorization} solves \eqref{eq:intro-heine}. Thus
  \[
    A_D(\xi,x)v_m(\xi,x)=v_m(\xi,\om x), \qquad
    C_m(\xi,x)v_m(\xi,x)=v_m(\xi,x).
  \]
  \item For every $x \in \C$ with $x^m \neq 1$, we have $v_m(\xi,x) \neq 0$; hence wherever $C_m(\xi,x) \neq I$, the vector $v_m(\xi,x)$ spans the unique fixed line of $C_m(\xi,x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{Step 1 (Determinant and trace)}
By \eqref{eq:det-A}, the determinant telescopes:
\[
  \det C_m(\xi,x) = \prod_{j=0}^{m-1} \frac{1-\om^j x}{1-\om^{j+1}x} = 1.
\]
For the trace, conjugate $A_D(\xi,x)$ to coordinates $(\sigma_q y, y)^t$ via the constant invertible matrix $\left(\begin{smallmatrix} 1 & \;\om - 1 \\ 1 & \;0 \end{smallmatrix}\right)$ ($\om \neq 1$). The step matrix becomes $S(x)/(1 - \om x)$ with $S(x) = S_0 + x S_1$, where
\[
  S_0 = \begin{pmatrix} 2 & -1 \\ 1 & 0 \end{pmatrix}, \qquad
  S_1 = \begin{pmatrix} -(\xi + \xi^{D-1}) & 1 \\ -\om & 0 \end{pmatrix}.
\]
The denominator product equals $\prod_{j=0}^{m-1}(1 - \om^{j+1}x) = 1 - x^m$. By cyclicity of the trace, the numerator
\[
  P(x) := \tr\bigl(S(\om^{m-1}x)\cdots S(x)\bigr)
\]
is a polynomial of degree at most $m$ invariant under $x \mapsto \om x$, hence $P(x) = \alpha_0 + \alpha_m x^m$.

Since $S_0$ has repeated eigenvalue $1$, we have $\alpha_0 = \tr(S_0^m) = 2$. Since $S_1$ has characteristic polynomial $(T+\xi)(T+\xi^{D-1})$, we have
\[
  \tr(S_1^m) = (-\xi)^m + (-\xi^{D-1})^m = 2(-1)^m.
\]
Multiplying by the orbit phase $\prod_{j=0}^{m-1}\om^j = \om^{m(m-1)/2} = (-1)^{m-1}$ yields $\alpha_m = -2$. Therefore
\[
  \tr C_m(\xi,x) = \frac{2 - 2x^m}{1 - x^m} = 2,
\]
so $(C_m-I)^2=0$ by Cayley--Hamilton. At $x=0$ the product reduces to
\[
 C_m(\xi,0)=U(\om-1)^m=U(m(\om-1))\ne I.
\]

\proofstep{Step 2 (Exact polynomial solution)}
The coefficients $A_\ell(\xi)$ satisfy
\[
  (1-\om^\ell)^2 A_\ell(\xi) = (1-\xi^{D(\ell-1)+1})(1-\xi^{D\ell-1})A_{\ell-1}(\xi) \qquad (1 \le \ell \le j_0 - 1).
\]
At $\ell = j_0$, one of the two factors on the right vanishes by definition of $j_0$, killing the $x^{j_0}$-term of $x(1-\xi\sigma_\om)(1-\xi^{D-1}\sigma_\om)R_m(\xi,x)$. Thus $R_m(\xi,x)$ solves \eqref{eq:intro-heine} at $s = \xi$, yielding
\[
  A_D(\xi,x) v_m(\xi,x) = v_m(\xi,\om x), \qquad C_m(\xi,x) v_m(\xi,x) = v_m(\xi,x).
\]

\proofstep{Step 3 (Nonvanishing and fixed line)}
At $x = 0$, $R_m(\xi,0) = 1$, so $v_m(\xi,0) \neq 0$. Suppose $x \neq 0$, $x^m \neq 1$, and $v_m(\xi,x) = 0$; then $R_m(\xi,x) = R_m(\xi,\om x) = 0$. Propagating along the $\om$-orbit via
\[
  (1-\om^k x)R_m(\xi,\om^{k+1}x)
  = \bigl(2 - (\xi+\xi^{D-1})\om^{k-1}x\bigr)R_m(\xi,\om^k x) - (1-\om^{k-1}x)R_m(\xi,\om^{k-1}x)
\]
(where $1-\om^k x \neq 0$ since $x^m \neq 1$) forces $R_m(\xi,\om^k x) = 0$ for all $0 \le k < m$. This gives $m$ distinct roots, contradicting $\deg R_m \le m - 2$ and $R_m(\xi,0) = 1$. Since $C_m$ is unipotent of rank $2$, its fixed subspace has dimension $1$ whenever $C_m \neq I$, and is spanned by $v_m(\xi,x)$.
\end{proof}

\begin{remark}[Curvature vs.\ crystalline Frobenius on $E_{-1}$]\label{rem:curvature-vs-crys}
Proposition~\ref{prop:curvature} underscores a key distinction: the $p$-step curvature $C_p(\xi,x)$ is always unipotent (trace $2$, determinant $1$) on the branch $\xi^p = 1$, whereas geometric crystalline Frobenius covers $(s,x) \mapsto (s^p,x^p)$ with determinant $p$ and trace $a_p(E_x)$. On the Legendre fiber $x = -1$ ($E_{-1} \colon Y^2 = X^3 - X$), crystalline Frobenius modulo $p^6$ has traces $a_3 = 0$, $a_5 = -2$, $a_7 = 0$ (characteristic polynomials $X^2+3$, $X^2+2X+5$, $X^2+7$), confirming that $C_p$ cannot supply the crystalline Frobenius seed. We return to this exact fiber $E_{-1}$ in Remark~\ref{rem:centralizer}.
\end{remark}

\section{Foreign-Prime Poles, Integral $q$-Frobenius Structures, and Cusp Constants}\label{sec:frobenius-cusps}

We now pass from the complex cyclotomic boundary to $p$-adic arithmetic. First we form the $q$-Frobenius ratios $\Phi_{p,c}$ and prove the sharp foreign-prime pole criterion ($p \mid m$). Next, using only that cyclotomic regularity together with localization at monic cyclotomic polynomials in $\Z[s]$, we prove unconditionally that $F_D(s,x) \in \Z_p[[u,x]]^\times$ and $Q_D(s,x) - Q_D(s^p,x^p)/[p]_q \in \Z_p[[u,x]]$ for \emph{all four} families $D \in \{2,3,4,6\}$ and \emph{every} prime $p \nmid D$. This simultaneously generalizes Shirai's $D=2$ integrality theorem \cite{Shirai2020} and gives a new $q$-deformation proof of classical mirror-map integrality \cite{KrattenthalerRivoal2010}. We close the section by determining the cusp constants $c_{p,0}$ via Asakura--Hagihara and proving the first-order jet condition $c_1 = c_0/2$.

\subsection{The $q$-Frobenius ratio and the foreign-prime pole law}

Fix $D \in \{2,3,4,6\}$ and a prime $p \nmid D$. For a scalar $c = c(s)$ independent of $x$, define
\begin{equation}\label{eq:Phi-pc}
  \Phi_{p,c}(s,x) = \eps_p N(s,x) K_p(q,c) N(s^p, x^p)^{-1}, \qquad K_p(q,c) = \begin{pmatrix} 1 & d_p c \\ 0 & d_p \end{pmatrix},
\end{equation}
with $\eps_p = (-1)^{(p-1)/2}$ for the geometric Legendre model ($D=2$, $p$ odd) and $\eps_p = 1$ for normalized general $D$. Because $U(L) K_p(q,c) = K_p(q,c) U(d_p L)$, one may replace $N(s,x)$ and $N(s^p,x^p)$ by $M(s,x,L)$ and $M(s^p,x^p,d_p L)$. By Proposition~\ref{prop:bidisk-fundamental},
\begin{equation}\label{eq:Phi-intertwining}
  A_D(s,x)\Phi_{p,c}(s,x) = \Phi_{p,c}(s,qx) A_D(s^p, x^p), \qquad
  \det \Phi_{p,c}(s,x) = d_p \frac{1 - x^p}{1 - x}.
\end{equation}

\begin{theorem}[Boundary limit and foreign-prime pole law]\label{thm:foreign-pole}
Let $D \in \{2,3,4,6\}$, let $p \nmid D$ be any prime, let $m > 1$ satisfy $\gcd(m,D) = 1$, and let $\xi$ be a primitive $m$-th root of unity with $\om = \xi^D$. Assume $c(s)$ is regular at $s = \xi$.
\begin{enumerate}
  \item For $m = p$, along the radial path $s = r\xi$ ($r \uparrow 1$) with $c(r\xi)$ bounded, locally uniformly on $|x| < 1$,
  \begin{equation}\label{eq:Phi-boundary}
    \lim_{r\uparrow 1} \Phi_{p,c}(r\xi, x) = \eps_p \begin{pmatrix} R_p(\xi,x) & 0 \\ \delta_\om R_p(\xi,x) & 0 \end{pmatrix} = \eps_p v_p(\xi,x)(1,0),
  \end{equation}
  whose rank-one image is the fixed line of $C_p(\xi,x)$ wherever $C_p(\xi,x) \neq I$.
  \item For general admissible $m > 1$ ($\gcd(m,D) = 1$), the formal $x$-series $\Phi_{p,c}(s,x)$ is coefficientwise regular at $s = \xi$ \emph{if and only if} $p \mid m$.
  \item Write $Q_D = G_D/F_D$ and $N_D = V U(Q_D)$, where
  \[
    V(s,x) = \begin{pmatrix} F_D(s,x) & 0 \\[4pt] \delta_q F_D(s,x) & \bigl((1-x)F_D(s,x)\bigr)^{-1} \end{pmatrix}
  \]
  is invertible and coefficientwise regular at $s = \xi$. Then the upper-right entry of the conjugated $q$-Frobenius matrix is
  \begin{equation}\label{eq:V-frame-entry}
    \bigl(\eps_p^{-1} V(s,x)^{-1} \Phi_{p,c}(s,x) V(s^p, x^p)\bigr)_{12}
    = d_p Q_D(s,x) - Q_D(s^p, x^p) + d_p c(s).
  \end{equation}
  When $p \nmid m$, this entry satisfies
  \begin{equation}\label{eq:foreign-residue}
    \lim_{s \to \xi} d_m\bigl(d_p Q_D(s,x) - Q_D(s^p, x^p) + d_p c(s)\bigr)
    = [p]_\om\left(J_D(x^m) - \frac{1}{p} J_D(x^{mp})\right),
  \end{equation}
  whose degree-$m$ coefficient is $[p]_\om \kappa_D \neq 0$ (see \eqref{eq:kappa-D}).
  \item More generally, every formal matrix $\Phi(s,x) \in M_2(\Q(s)[[x]])$ satisfying the intertwining equation $A_D(s,x)\Phi(s,x) = \Phi(s,qx)A_D(s^p, x^p)$ has the form
  \[
    \Phi(s,x) = N_D(s,x)\begin{pmatrix} \alpha(s) & \beta(s) \\ 0 & d_p \alpha(s) \end{pmatrix} N_D(s^p, x^p)^{-1}.
  \]
  If $\Phi(s,0)$ is regular and invertible at $s = \xi$ with $p \nmid m$, then $\alpha(\xi) \neq 0$ and $\beta$ is regular at $\xi$, so the simple pole \eqref{eq:foreign-residue} persists.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Step 1 (Radial limit at $m = p$)}
Using $K_p(q,c) = D_p U(d_p c)$, rewrite
\[
  \Phi_{p,c}(s,x) = \eps_p \bigl(N_D(s,x) D_p\bigr) U(d_p c) N_D(s^p, x^p)^{-1}.
\]
Along $s = r\xi$ ($r \uparrow 1$), we have $s^p = r^p \uparrow 1$ on the real axis, so $N_D(s^p,x^p) \to N_0(x^p)$ (Proposition~\ref{prop:real-limit}), $N_D(s,x)D_p \to v_p(\xi,x)(1,0)N_0(x^p)$ (Theorem~\ref{thm:block-factorization}), and $U(d_p c) \to I$ since $d_p \to 0$ and $c$ is bounded. Cancelling $N_0(x^p)$ against $N_0(x^p)^{-1}$ yields \eqref{eq:Phi-boundary}, and Proposition~\ref{prop:curvature}(3) identifies its image with the fixed line of $C_p(\xi,x)$.

\proofstep{Step 2 (Reduction to the $V$-frame and $p \mid m$ vs.\ $p \nmid m$)}
Since $F_D(s,0) = 1$ and $\det N_D = (1-x)^{-1}$, we have $N_D = V U(Q_D)$ with both $V(s,x)$ and $V(s^p,x^p)$ regular and invertible at $s = \xi$ by Theorem~\ref{thm:block-factorization}. Writing $Q' = Q_D(s^p, x^p)$, direct multiplication gives
\[
  \eps_p^{-1} V(s,x)^{-1} \Phi_{p,c}(s,x) V(s^p, x^p)
  = U(Q_D) K_p(q,c) U(-Q')
  = \begin{pmatrix} 1 & d_p Q_D - Q' + d_p c \\ 0 & d_p \end{pmatrix}.
\]
Thus $\Phi_{p,c}$ is regular at $\xi$ if and only if \eqref{eq:V-frame-entry} is. By Theorem~\ref{thm:block-factorization}, $d_m Q_D(s,x) \to J_D(x^m)$ coefficientwise as $s \to \xi$. There are three cases:
\begin{itemize}
  \item \itemhead{Case $m = p$}
  Regularity holds by Step~1 (indeed $d_p Q_D - Q' \to J_D(x^p) - J_D(x^p) = 0$ at $s = \xi$).

  \item \itemhead{Case $m = pk$ ($k > 1$)}
  Here $\xi^p$ has primitive order $k$ ($\gcd(k,D)=1$) and $d_m = d_p [k]_{q^p}$. Multiplying \eqref{eq:V-frame-entry} by $[k]_{q^p}$ gives
  \[
    d_m Q_D(s,x) - [k]_{q^p} Q_D(s^p,x^p) + d_m c(s) \longrightarrow J_D(x^m) - J_D(x^{pk}) + 0 = 0.
  \]
  Since $[k]_{q^p} = (1-s^{Dm})/(1-s^{Dp})$ has a simple zero at $\xi$ (as $s^{Dp} = \om^p \neq 1$), \eqref{eq:V-frame-entry} has a removable singularity at $\xi$.

  \item \itemhead{Case $p \nmid m$}
  Now $\xi^p$ still has primitive order $m$, so $[m]_{q^p} Q_D(s^p,x^p) \to J_D(x^{mp})$. By L'H\^opital's rule at $q = \om$,
  \[
    \frac{d_m}{[m]_{q^p}} = \frac{1-q^m}{1-q^{pm}}\, d_p \longrightarrow \frac{1}{p}[p]_\om.
  \]
  Multiplying \eqref{eq:V-frame-entry} by $d_m$ yields \eqref{eq:foreign-residue}. Since $[p]_\om \neq 0$ (as $p \nmid m$) and $\kappa_D \neq 0$, the degree-$m$ coefficient is nonzero, giving a simple pole at $s = \xi$.
\end{itemize}

\proofstep{Step 3 (General horizontal cusp maps)}
Write
\[
 K(s,x)=N_D(s,x)^{-1}\Phi(s,x)N_D(s^p,x^p)=\sum_{n\ge 0}K_n(s)x^n.
\]
The intertwining relation becomes
\[
  K(s,qx) = U(q-1)K(s,x)U(-(q^p-1)).
\]
The operator $X \mapsto U(q-1) X U(-(q^p-1))$ on $M_2(\Q(s))$ is unipotent (all eigenvalues equal $1$), whereas $q^n \neq 1$ in $\Q(s)$ for $n \ge 1$; hence $K_n = 0$ for every $n \ge 1$.

For $n = 0$, $K_0 U(q^p-1) = U(q-1)K_0$ forces $K_0 = \left(\begin{smallmatrix} \alpha & \;\beta \\ 0 & \;d_p\alpha \end{smallmatrix}\right)$. Because $N_D(s,0) = I$, we have $K_0 = \Phi(s,0)$. Regularity and invertibility at $\xi$ force $\alpha(\xi) \neq 0$ and $\beta$ regular at $\xi$, reducing to Step~2 with $c = \beta/(d_p\alpha)$.
\end{proof}

\subsection{Cyclotomic proof of integral $q$-Frobenius structures and mirror maps}

We now prove our central integrality theorem. The mechanism is a simple algebraic criterion characterizing when an element of the cyclotomic localization of $\Z[s]$ lies in $\Z_p[[s-1]]$:

\begin{lemma}[Cyclotomic-denominator integrality criterion]\label{lem:cyc-integrality}
Let $p$ be a prime and let
\[
  S_{\mathrm{cyc}} := \Z[s]\bigl[\{\Phi_m(s)^{-1} : m \ge 1\}\bigr] \subset \Q(s)
\]
be the localization of $\Z[s]$ at all cyclotomic polynomials $\Phi_m(s)$. Embed $S_{\mathrm{cyc}} \hookrightarrow \Q_p((s-1))$ via $v = s - 1$. An element $r(s) \in S_{\mathrm{cyc}}$ lies in $\Z_p[[v]]$ \emph{if and only if} $r(s)$ is regular (as a complex rational function) at $s = 1$ and at every primitive $p^k$-th root of unity $\xi_{p^k}$ ($k \ge 1$).
\end{lemma}

\begin{proof}
Write $r(s) = P(s)/\prod_{m} \Phi_m(s)^{e_m}$ with $P(s) \in \Z[s]$ and integers $e_m \ge 0$. Because every cyclotomic polynomial $\Phi_m(s) \in \Z[s]$ is \emph{monic} and irreducible over $\Q$, whenever $P(\xi_m) = 0$ for a primitive $m$-th root of unity $\xi_m$, Euclidean division by the monic polynomial $\Phi_m(s)$ leaves the quotient $P(s)/\Phi_m(s)$ inside $\Z[s]$. Cancelling all such factors yields a reduced representation
\[
  r(s) = \frac{P_0(s)}{\prod_{m} \Phi_m(s)^{e'_m}}, \qquad P_0(s) \in \Z[s],
\]
in which $e'_m > 0$ if and only if $r(s)$ has a pole at $\xi_m \in \C$.

Now examine $\Phi_m(1 + v) \in \Z_p[[v]]$. For $m = 1$, $\Phi_1(1+v) = v$ is non-invertible in $\Z_p[[v]]$; for $m = p^k$ ($k \ge 1$), $\Phi_{p^k}(1) = p \notin \Z_p^\times$, so $\Phi_{p^k}(1+v)$ is non-invertible in $\Z_p[[v]]$. For every $m$ that is \emph{not} a power of $p$, recall that $\Phi_m(1) = \ell$ if $m = \ell^r$ for a prime $\ell \neq p$, and $\Phi_m(1) = 1$ if $m$ has at least two distinct prime factors; in either case $\Phi_m(1) \in \Z_p^\times$, so $\Phi_m(1+v) \in \Z_p[[v]]^\times$ is a unit.

Hence if $r(s)$ has no poles at $s = 1$ or $\xi_{p^k}$ ($k \ge 1$), then $e'_1 = e'_{p^k} = 0$ for all $k \ge 1$, so every denominator factor is a unit in $\Z_p[[v]]$ and $r(s) \in \Z_p[[v]]$. Conversely, if $e'_{p^k} > 0$ for some $k \ge 0$, then $r(s)$ has a pole inside the open disk $|v|_p < 1$ (at $v = \xi_{p^k} - 1$), contradicting membership in $\Z_p[[v]]$.
\end{proof}

\begin{theorem}[Integral $q$-Frobenius structures for all four families]\label{thm:cyclotomic-integrality}
Let $D \in \{2,3,4,6\}$ and let $p \nmid D$ be any prime (including $p = 2$ when $D = 3$). Set $u = q - 1$ and $s = (1+u)^{1/D} \in \Z_p[[u]]^\times$, so that $\Z_p[[u]] = \Z_p[[s-1]]$. Then:
\begin{enumerate}
  \item $F_D(s,x) \in 1 + x\Z_p[[u,x]] \subset \Z_p[[u,x]]^\times$, and
  \begin{equation}\label{eq:Q-integrality}
    Q_D(s,x) - \frac{Q_D(s^p, x^p)}{[p]_q} \in \Z_p[[u,x]].
  \end{equation}
  \item The $q$-difference transport matrix $A_D(s,x)$ lies in $\GL_2(\Z_p[[u,x]])$. For every $c(q) \in \Z_p[[u]]$, the $q$-Frobenius matrix $\Phi_{p,c}(s,x)$ lies in $M_2(\Z_p[[u,x]])$ and satisfies
  \[
    A_D(s,x)\Phi_{p,c}(s,x) = \Phi_{p,c}(s,qx)A_D(s^p,x^p).
  \]
  \item Under the integral basis change $J(x) = \left(\begin{smallmatrix} 0 & \;1-x \\ 1 & \;0 \end{smallmatrix}\right) \in \GL_2(\Z_p[[u,x]])$ to Shirai's ordered cusp basis $(e'_1, e_2)$, the matrix $J(x)\Phi_{p,c}(s,x)J(x^p)^{-1}$ has determinant $[p]_q$ and carries the Hodge line into $[p]_q \cdot \Z_p[[u,x]]^2$; in the unit-root basis $(e'_1, e'_2)$, it takes the form
  \begin{equation}\label{eq:shirai-unit-frame}
    \eps_p \begin{pmatrix} d_p F'/F & 0 \\ d_p \tilde{a} & F/F' \end{pmatrix}, \qquad
    \tilde{a} = F F'\left(Q_D - \frac{Q'_D}{d_p} + c\right) \in \Z_p[[u,x]],
  \end{equation}
  where primes denote $(s^p, x^p)$. In particular, for $D = 2$ and odd $p$, this recovers Shirai's integral $(\ph,\Ga)$-module \cite[(37)--(38), Theorem~4.2]{Shirai2020}.
  \item For every $c(q) \in \Z_p[[u]]$, reducing $\Phi_{p,c}(s,x)$ modulo $[p]_q$ in $\Z_p[\xi_p][[x]]$ yields the exact same power series as the radial boundary limit $\eps_p v_p(\xi_p, x)(1,0)$ in \eqref{eq:Phi-boundary}.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Step 1 (Membership in $S_{\mathrm{cyc}}$)}
Because $1 - s^k = -\prod_{m \mid k}\Phi_m(s)$, every denominator in $A_n(s)$ and $B_n(s)$ in \eqref{eq:An-Bn} is a product of cyclotomic polynomials, so $A_n(s)$ and $A_n(s)B_n(s)$ lie in $S_{\mathrm{cyc}}$. Since $F_D(s,0) = 1$, each $x$-coefficient of $F_D(s,x)^{-1}$ is an integer polynomial in $A_1(s),\dots,A_n(s)$, hence also lies in $S_{\mathrm{cyc}}$.

Consequently, every $x$-coefficient of $Q_D(s,x) = G_D(s,x)F_D(s,x)^{-1}$ lies in $S_{\mathrm{cyc}}$. Substituting $s \mapsto s^p$ preserves $S_{\mathrm{cyc}}$ (sending $1-s^k$ to $1-s^{pk}$), and $1/d_p = (1-s^D)/(1-s^{Dp}) \in S_{\mathrm{cyc}}$. Thus every $x$-coefficient of $F_D(s,x)$ and of
\[
  R_{p,D}(s,x) := Q_D(s,x) - \frac{Q_D(s^p, x^p)}{d_p}
\]
belongs to $S_{\mathrm{cyc}}$.

\proofstep{Step 2 (Proof of (1) via Lemma~\ref{lem:cyc-integrality})}
Since $p \nmid D$, we have $\gcd(p^k, D) = 1$ for every $k \ge 0$.

For $F_D(s,x)$, each $A_n(s)$ is regular at $s = 1$ (Proposition~\ref{prop:real-limit}) and at every primitive $p^k$-th root $\xi_{p^k}$ ($k \ge 1$) by Theorem~\ref{thm:block-factorization}. By Lemma~\ref{lem:cyc-integrality}, $A_n(s) \in \Z_p[[s-1]] = \Z_p[[u]]$ for all $n \ge 0$, so $F_D(s,x) \in 1 + x\Z_p[[u,x]]$.

For $R_{p,D}(s,x) = \bigl(d_p Q_D(s,x) - Q_D(s^p,x^p)\bigr)/d_p$, we check regularity at every $p$-power root of unity:
\begin{enumerate}
  \item \itemhead{At $s = 1$}
  $Q_D(s,x)$ and $Q_D(s^p,x^p)$ are regular (Proposition~\ref{prop:real-limit}) and $d_p(1) = p \neq 0$, so $R_{p,D}$ is regular at $s = 1$.

  \item \itemhead{At $s = \xi_p$ ($k = 1$)}
  By Step~2 of Theorem~\ref{thm:foreign-pole}, the numerator $d_p Q_D(s,x) - Q_D(s^p,x^p)$ is coefficientwise regular at $\xi_p$ and vanishes there (evaluating to $J_D(x^p) - J_D(x^p) = 0$). Since $p \nmid D$, $\xi_p^D$ has primitive order $p$, so $d_p(s) = (1-s^{Dp})/(1-s^D)$ has a simple zero at $\xi_p$; hence $R_{p,D}$ is regular at $\xi_p$.

  \item \itemhead{At $s = \xi_{p^k}$ ($k \ge 2$)}
  By Theorem~\ref{thm:foreign-pole}(2) applied to $m = p^k$ ($p \mid m$), the numerator $d_p Q_D(s,x) - Q_D(s^p,x^p)$ is coefficientwise regular at $\xi_{p^k}$. Moreover, $\xi_{p^k}^D$ has order $p^k \ge p^2$, so $\xi_{p^k}^{Dp}$ has order $p^{k-1} > 1$ and $d_p(\xi_{p^k}) \neq 0$; hence $R_{p,D}$ is regular at $\xi_{p^k}$.
\end{enumerate}
Applying Lemma~\ref{lem:cyc-integrality} coefficientwise proves \eqref{eq:Q-integrality}.

\proofstep{Step 3 (Proof of (2) and (3))}
In \eqref{eq:transport-matrix}, $\alpha_D(s) = (1 + s + \cdots + s^{D-2})/(1 + s + \cdots + s^{D-1})^2$ evaluates at $s = 1$ to $(D-1)/D^2 \in \Z_p$ since $p \nmid D$, so $\alpha_D(s) \in \Z_p[[u]]$. Since $1 - qx$ and $\det A_D = (1-x)/(1-qx)$ are units in $\Z_p[[u,x]]$, we obtain $A_D(s,x) \in \GL_2(\Z_p[[u,x]])$.

Similarly, in $V(s,x)$ from Theorem~\ref{thm:foreign-pole}(3), $F_D \in \Z_p[[u,x]]^\times$, $\delta_q F_D = \sum_{n\ge 1}[n]_q A_n(s)x^n \in \Z_p[[u,x]]$, and $(1-x)^{-1} \in \Z_p[[u,x]]^\times$, so both $V(s,x)$ and $V(s^p,x^p)$ lie in $\GL_2(\Z_p[[u,x]])$. Writing
\[
  \Phi_{p,c}(s,x) = \eps_p V(s,x) \begin{pmatrix} 1 & d_p\bigl(R_{p,D}(s,x) + c(q)\bigr) \\ 0 & d_p \end{pmatrix} V(s^p, x^p)^{-1},
\]
integrality \eqref{eq:Q-integrality} implies $\Phi_{p,c}(s,x) \in M_2(\Z_p[[u,x]])$ for every $c \in \Z_p[[u]]$, and the second basis vector at $x = 0$ (the Hodge line) maps into $d_p \Z_p[[u,x]]^2$.

Conjugating by $J(x) = \left(\begin{smallmatrix} 0 & \;1-x \\ 1 & \;0 \end{smallmatrix}\right)$ multiplies the determinant \eqref{eq:Phi-intertwining} by $(1-x)/(1-x^p)$, yielding $d_p = [p]_q$. Passing to the unit-root basis subtracts the slope $(1-x)\delta_q F_D / F_D$ from the first entry, transforming $J(x) M(s,x,L)$ to $\left(\begin{smallmatrix} 0 & \;1/F_D \\ F_D & \;H_D \end{smallmatrix}\right)$ and giving \eqref{eq:shirai-unit-frame} (matching \cite[(37)]{Shirai2020} for $D=2$, since $H_2$ and Shirai's logarithmic solution differ by a regular solution vanishing at $x = 0$).

\proofstep{Step 4 (Proof of (4))}
First set $c = 0$. Every $x$-coefficient of $\Phi_{p,0}$ lies in $S_{\mathrm{cyc}} \cap \Z_p[[u]]$ and is regular at $\xi_p$. Clearing monic cyclotomic denominators over $\Z[s]$ and cancelling common factors shows that reducing modulo $[p]_q$ in $\Z_p[[u]]/([p]_q) \cong \Z_p[\xi_p]$ evaluates the exact same rational function at $s = \xi_p$ as the complex radial limit \eqref{eq:Phi-boundary}. Adding any $c \in \Z_p[[u]]$ shifts $\Phi_{p,c}$ by a multiple of $[p]_q$, leaving its reduction modulo $[p]_q$ unchanged.
\end{proof}

\begin{corollary}[$q$-deformation proof of classical mirror-map integrality]\label{cor:mirror-maps}
For each $D \in \{2,3,4,6\}$, the classical mirror map $q_{\mathrm{mirror}, D}(x) := x\exp\bigl(J_D(x)\bigr)$ satisfies
\[
  q_{\mathrm{mirror}, D}(x) \in \Z[1/D][[x]].
\]
\end{corollary}

\begin{proof}
Fix any prime $p \nmid D$ (including $p = 2$ when $D = 3$). Evaluating \eqref{eq:Q-integrality} at $u = 0$ ($s = 1$, $d_p = p$) gives
\[
  p J_D(x) - J_D(x^p) = p h(x) \qquad \text{for some } h(x) \in x\Z_p[[x]].
\]
Set $S(x) := \exp(J_D(x)) = 1 + \sum_{k\ge 1} a_k x^k \in 1 + x\Q[[x]]$. For every prime $p$ (including $p = 2$) and every $k \ge 1$, Legendre's formula gives
\[
  v_p\Bigl(\frac{p^k}{k!}\Bigr) = k - \frac{k - s_p(k)}{p - 1} = \frac{(p-2)k + s_p(k)}{p - 1} \ge 1,
\]
where $s_p(k) \ge 1$ is the sum of base-$p$ digits of $k$ (for $p = 2$, $v_2(2^k/k!) = s_2(k) \ge 1$). Hence $S(x)^p/S(x^p) = \exp(p h(x)) = 1 + p H(x)$ with $H(x) \in x\Z_p[[x]]$.

We now apply Dieudonn\'e--Dwork induction on $n \ge 1$. Assume $a_1, \dots, a_{n-1} \in \Z_p$ and equate coefficients of $x^n$ in
\[
  S(x)^p - S(x^p) = p\, S(x^p) H(x).
\]
On the right-hand side, since $H(0) = 0$, only $a_k$ with $pk < n$ appear, so the $x^n$-coefficient lies in $p\Z_p$. On the left-hand side, expanding $\bigl(1 + \sum_{k<n} a_k x^k + a_n x^n + \cdots\bigr)^p$ by the multinomial theorem gives
\[
  p a_n + (a_{n/p}^p - a_{n/p})\mathbf{1}_{p \mid n} \pmod{p\Z_p},
\]
and $a_{n/p}^p \equiv a_{n/p} \pmod{p\Z_p}$ by Fermat's little theorem. Thus $p a_n \in p\Z_p$, so $a_n \in \Z_p$. Since this holds for every prime $p \nmid D$, we conclude $S(x) \in \Z[1/D][[x]]$.
\end{proof}

\subsection{Geometric cusp constants across the four families}

Consider the cyclic differential module $M_D$ generated by $\eta$ with relation $\theta^2 \eta = x(\theta+a)(\theta+b)\eta$, equipped at the logarithmic cusp $x = 0$ with the ordered residue basis $(-\theta\eta, \eta)$. For Legendre ($D=2$), solution coordinates $(y,v) = (y,\theta y)$ represent the de Rham class $(1-x)(v\eta - y\theta\eta)$ (up to scaling $\om = dX/(2Y)$ by $2$), matching the $x = 0$ specialization $N_0(0) = I$.

\begin{proposition}[Application of Asakura--Hagihara \cite{AsakuraHagihara2026}]\label{prop:cusp-constants}
Let $D \in \{2,3,4,6\}$ and let $p \nmid D$ be an odd prime. In the residue basis $(-\theta\eta, \eta)$ at $x = 0$, the overconvergent Frobenius structure on $M_D$ for the lift $x \mapsto x^p$ (normalized by dividing out the scalar eigenvalue on the first residue line) has matrix
\begin{equation}\label{eq:cusp-matrix-1}
  \begin{pmatrix} 1 & p c_{p,0} \\ 0 & p \end{pmatrix}, \qquad
  c_{p,0} = -\Bigl(1 - \frac{1}{p}\Bigr)\log_p C_D \in \Z_p,
\end{equation}
with $(C_2, C_3, C_4, C_6) = (16, 27, 64, 432)$. Moreover, for every prime $p \nmid D$ (including $p = 2$ when $D = 3$), $\log_p C_D \neq 0$ and $c_{p,0} \in \Z_p \setminus \{0\}$. For the Legendre model ($D=2$), restoring the unramified sign multiplies \eqref{eq:cusp-matrix-1} by $\eps_p = (-1)^{(p-1)/2}$.
\end{proposition}

\begin{proof}
Apply \cite[Lemma~4.6, Definition~4.8, and Theorem~4.9, eq.~(4.5)]{AsakuraHagihara2026} with numerator parameters $(a,b) = (1/D, 1-1/D)$ and denominator parameters $(1,1)$. Since $(\Z/D\Z)^\times = \{\pm 1\}$, the Dwork prime map permutes $\{a,b\}$. The ordered basis $(\theta\eta, -\eta)$ of \cite[Lemma~4.6]{AsakuraHagihara2026} is the negative of $(-\theta\eta,\eta)$, leaving \eqref{eq:cusp-matrix-1} unchanged. Taking indices $1$ and $2$ in \cite[(4.5)]{AsakuraHagihara2026} gives
\[
  c_{p,0} = \widetilde{\psi}_p^{(0)}(a) + \widetilde{\psi}_p^{(0)}(b) - 2\widetilde{\psi}_p^{(0)}(1),
\]
where $\widetilde{\psi}_p^{(0)}(1) = 0$ and $\sum_{j=1}^{N-1} \widetilde{\psi}_p^{(0)}(j/N) = -N(1-1/p)\log_p N$ for $p \nmid N$ by \cite[Theorem~2.4]{AsakuraHagihara2026}. The same inclusion-exclusion as in Proposition~\ref{prop:real-limit} yields $c_{p,0} = -(1-1/p)\log_p C_D$. Since $C_D \in \Z_{>1}$ is a $p$-unit that is not a root of unity in $\Z_p^\times$ (the only positive integer root of unity is $1$), we have $\log_p C_D \neq 0$; for $p = 2$ and $D = 3$, $C_3 = 27 \equiv 3 \pmod 8$ gives $\log_2 27 \in 4\Z_2 \setminus \{0\}$ and $c_{2,0} = -\frac{1}{2}\log_2 27 \in 2\Z_2 \setminus \{0\}$. For the Legendre unramified sign $\eps_p = (-1)^{(p-1)/2}$, see \cite[(3)--(4)]{Shirai2020}.
\end{proof}

\begin{remark}[Independent Tate-curve verification and numerical residues]\label{rem:tate-check}
For $D = 2$, inverting $j(Q_{\mathrm{Tate}}) = Q_{\mathrm{Tate}}^{-1} + 744 + \cdots$ against $j(x) = 256(1-x+x^2)^3/(x^2(1-x)^2)$ gives $Q_{\mathrm{Tate}} = x^2/256 + O(x^3)$, whose square root is $t = x/16 + O(x^2)$. Under $\ph(x) = x^p$, $\ph(t) = 16^{p-1} t^p(1 + O(t))$, so in the horizontal logarithmic frame $U(\log t)$ comparing $\ph(t)$ to $t^p$ yields $\log_p(t^p/\ph(t))|_{t=0} = -(p-1)\log_p 16 = p c_{p,0}$, independently confirming both sign and factor $p$ in \eqref{eq:cusp-matrix-1}. Evaluating $c_{p,0}$ for $D=2$ via $\log_p 16$ and independently via the finite harmonic sums of \cite[(2.1)]{AsakuraHagihara2026} gives:
\begin{center}
\begin{tabular}{rrr}
\toptablerule
$p$ & $c_{p,0} \bmod p^8$ & $\eps_p p c_{p,0} \bmod p^9$ \\
\midtablerule
$3$ & $1718$ & $14529$ \\
$5$ & $250303$ & $1251515$ \\
$7$ & $323910$ & $38086237$ \\
\bottomtablerule
\end{tabular}
\end{center}
\end{remark}

\subsection{First-order jet condition and a product-rule correction in Shirai v1, \S9}\label{sec:shirai-jet}

We now pin down the linear $(q-1)$-jet of $c(q) = c_0 + c_1 u + O(u^2) \in \Z_p[[u]]$ for all four families ($D \in \{2,3,4,6\}$, $p \nmid D$ odd).

\begin{proposition}\label{prop:shirai-jet}
Let $D \in \{2,3,4,6\}$, let $p \nmid D$ be an odd prime, and write $c(q) = c_0 + c_1 u + O(u^2) \in \Z_p[[u]]$ with $c_0 = -(1-1/p)\log_p C_D$.
\begin{enumerate}
  \item In the unit-root basis \eqref{eq:shirai-unit-frame}, the normalized cusp matrix at $x = 0$ expands as
  \begin{equation}\label{eq:A0-A1}
    \mathcal{A}(u) = \begin{pmatrix} d_p & 0 \\ d_p c(q) & 1 \end{pmatrix} = \mathcal{A}_0 + u\mathcal{A}_1 + O(u^2), \qquad
    \mathcal{A}_0 = \begin{pmatrix} p & 0 \\ p c_0 & 1 \end{pmatrix}, \quad
    \mathcal{A}_1 = \begin{pmatrix} \binom{p}{2} & 0 \\ \binom{p}{2}c_0 + p c_1 & 0 \end{pmatrix}.
  \end{equation}
  The first-order comparison equation $p\mathcal{A}_0 B = B\mathcal{A}_0 + \mathcal{A}_1$ \cite[(40)]{Shirai2020} admits a solution $B \in M_2(\Z_p)$ \emph{if and only if}
  \begin{equation}\label{eq:c1-half}
    c_1 = \frac{c_0}{2},
  \end{equation}
  in which case $B = \diag(1/2, 0)$ is a solution (extending uniquely over $\Z_p[[x]]$ for positive $x$-degrees). In particular, the linear polynomial $c(q) = c_0(1+q)/2 = c_0(1+u/2)$ satisfies the first-order comparison.
  \item Modifying $c(q)$ by any $u^2 b(u)$ ($b \in \Z_p[[u]]$) preserves filtered $[p]_q$-divisibility, the shift relation, and the comparison modulo $u^2$: the $(p,u)$-adically convergent filtered gauge $U(h)$ with $h(q) = u\sum_{n\ge 0} u_n b(u_n)$ ($u_n = q^{p^n}-1$) satisfies $h(q) - h(q^p)/d_p = u^2 b(u)$ and $U(h) \equiv I \pmod{u^2}$.
  \item By contrast, for $\gamma_p = \log_p C_D$, the constant conjugation $U(-\gamma_p) D_p U(\gamma_p)$ has upper-right entry $(1 - d_p)\gamma_p \equiv \gamma_p \not\equiv 0 \pmod{d_p}$ in the torsion-free ring $\Z_p[[u]]/(d_p) \cong \Z_p[\zeta_p]$, and therefore violates filtered $[p]_q$-divisibility \cite[Definition~3.2(iii-a), Theorem~4.2(i)]{Shirai2020}.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{Part (1)}
At $x = 0$, $F = F' = 1$ and $\tilde{a}|_{x=0} = c(q)$ in \eqref{eq:shirai-unit-frame}. Expanding $d_p = p + \binom{p}{2}u + O(u^2)$ gives $d_p c(q) = p c_0 + (\binom{p}{2}c_0 + p c_1)u + O(u^2)$, proving \eqref{eq:A0-A1}. Writing $B = (b_{ij})$, the matrix equation $p\mathcal{A}_0 B - B\mathcal{A}_0 = \mathcal{A}_1$ gives
\begin{align*}
  (1,2)\text{-entry:}\quad & (p^2 - 1)b_{12} = 0 \implies b_{12} = 0, \\
  (2,2)\text{-entry:}\quad & p^2 c_0 b_{12} + (p - 1)b_{22} = 0 \implies b_{22} = 0, \\
  (1,1)\text{-entry:}\quad & (p^2 - p)b_{11} = \binom{p}{2} \implies b_{11} = \frac{1}{2}, \\
  (2,1)\text{-entry:}\quad & p^2 c_0 b_{11} + p b_{21} - p b_{21} - p c_0 b_{22} = \binom{p}{2}c_0 + p c_1.
\end{align*}
The variable $b_{21}$ cancels identically, leaving $\frac{1}{2}p^2 c_0 = \frac{1}{2}p(p-1)c_0 + p c_1$, i.e., $c_1 = c_0/2$. Setting $B = \diag(1/2,0)$ solves the cusp equation. For positive $x$-degrees, $B \mapsto p\mathcal{A}_0 \ph(B)\mathcal{A}_0^{-1}$ preserves $M_2(\Z_p[[x]])$ (since $p\mathcal{A}_0^{-1} = \left(\begin{smallmatrix} 1 & \;0 \\ -pc_0 & \;p \end{smallmatrix}\right)$ is integral) and multiplies $x$-valuations on $x M_2(\Z_p[[x]])$ by at least $p$, so the geometric series solving the remaining $x$-error converges in $M_2(\Z_p[[x]])$.

\proofstep{Part (2)}
Since $u_n = (1+u)^{p^n}-1 \in (p,u)^{n+1}$, the series $h(q) = u\sum_{n\ge 0} u_n b(u_n)$ converges in $u^2\Z_p[[u]]$. Because $u_1/d_p = u$, telescoping gives $h(q) - h(q^p)/d_p = u^2 b(u)$, hence
\[
  U(h(q)) K_p(q,c) U(-h(q^p)) = K_p\bigl(q, c + u^2 b(u)\bigr).
\]

\proofstep{Part (3)}
The Eisenstein polynomial $d_p$ gives a torsion-free quotient $\Z_p[[u]]/(d_p)\cong\Z_p[\zeta_p]$. In this quotient $(1-d_p)\gamma_p$ equals $\gamma_p=\log_p C_D\ne 0$.
\end{proof}

\begin{remark}[Note on \cite{Shirai2020}, \S9]\label{rem:shirai-v1}
In version~1 of \cite[pp.~27--28]{Shirai2020} (22 June 2020; no later version or journal publication was located), the displayed cusp expansion for $D = 2$ writes $p b_1$ alone in the lower-left entry of $\mathcal{A}_1$ while defining $b_1$ as the $u$-coefficient of $\tilde{a}(0) = c(q)$. With that definition, differentiating $d_p c(q)$ by the product rule adds $\binom{p}{2}c_0$ to \eqref{eq:A0-A1} and forces $c_1 = c_0/2$. Notably, the formal coboundary shear $-\gamma_p(1 - 1/d_p)$ expands over $\Q_p[[u]]$ as
\begin{equation}\label{eq:coboundary-expansion}
  -\gamma_p\Bigl(1 - \frac{1}{d_p}\Bigr) = -\Bigl(1 - \frac{1}{p}\Bigr)\gamma_p\Bigl(1 + \frac{u}{2}\Bigr) + \frac{p^2 - 1}{12p}\gamma_p u^2 + O(u^3),
\end{equation}
matching $c_0(1+u/2)$ to first order and diverging at $u^2$.
\end{remark}

\section{Commuting Shears, Lattice Dichotomy, and Cyclotomic Obstructions}\label{sec:commuting-obstructions}

Remark~\ref{rem:shirai-v1} raises an immediate question: since the first-order jet $c_1 = c_0/2$ agrees with the formal coboundary $-\gamma(1 - 1/d_p)$, can higher-order terms be chosen so that $K_p$ and $K_\ell$ commute for distinct primes $p \neq \ell$? Around $q = 1$ the answer is completely positive. At roots of unity, however, a three-line matrix calculation breaks commutation, even when $p$ and $\ell$ live on separate variables $(q_p, q_\ell)$.

\subsection{Complete formal classification of commuting shears at $q=1$}

Work over a characteristic-zero scalar field $K$ with trivial action of $q \mapsto q^p$. For distinct primes $p \neq \ell$, the commutator $K_p(q, c_p) K_\ell(q^p, c_\ell) - K_\ell(q, c_\ell) K_p(q^\ell, c_p)$ is supported in its upper-right entry:
\begin{equation}\label{eq:commutator-cocycle}
  \bigl(K_p(q,c_p)K_\ell(q^p,c_\ell) - K_\ell(q,c_\ell)K_p(q^\ell,c_p)\bigr)_{12}
  = d_{p\ell}\left(c_p(q) - \frac{c_p(q^\ell)}{d_\ell} - c_\ell(q) + \frac{c_\ell(q^p)}{d_p}\right).
\end{equation}

\begin{theorem}\label{thm:formal-classification}
Let $K$ be a field of characteristic zero, $\gamma\in K$, and $p,\ell$ distinct primes. For $u=q-1$, consider the equation
\[
 K_p(q,c_p)K_\ell(q^p,c_\ell)=K_\ell(q,c_\ell)K_p(q^\ell,c_p).
\]
A pair $c_p,c_\ell\in K[[u]]$ solves this equation with $c_{j,0}=-(1-1/j)\gamma$ and $c_{j,1}=c_{j,0}/2$ for $j\in\{p,\ell\}$ if and only if there exists a formal series
\begin{equation}\label{eq:formal-potential}
  h(e^t) = (e^t - 1)\sum_{\substack{k \ge -1 \\ k \neq 0}} H_k t^k \in K[[t]] \qquad (q = e^t,\; H_{-1} = -\gamma)
\end{equation}
such that
\begin{equation}\label{eq:formal-coboundary}
  c_j(q) = h(q) - \frac{h(q^j)}{d_j} \qquad (j \in \{p,\ell\}).
\end{equation}
The potential $h$ is unique modulo $Ku$. Its associated shears have quadratic coefficient
\[
 c_{j,2}=\frac{1}{12}(1-1/j)\gamma+(1-j)H_1.
\]
\end{theorem}

\begin{proof}
Set $t = \log(1+u)$ (so $q = e^t$, $q^j = e^{jt}$) and $f_j(t) = c_j(e^t)/(e^t - 1) = \sum_{k \ge -1} f_{j,k} t^k \in K((t))$. Since $d_j = (e^{jt}-1)/(e^t-1)$, dividing \eqref{eq:commutator-cocycle} by $d_{p\ell}(e^t - 1)$ gives $f_p(t) - f_p(\ell t) = f_\ell(t) - f_\ell(pt)$, i.e.,
\[
  (1 - \ell^k) f_{p,k} = (1 - p^k) f_{\ell,k} \qquad (k \ge -1).
\]
For every $k \neq 0$, both $1 - p^k$ and $1 - \ell^k$ are nonzero in $K$, yielding a unique $H_k \in K$ with $f_{j,k} = (1 - j^k) H_k$. For $k = 0$, the equation is $0 = 0$.

Expanding $u = e^t - 1 = t + \frac{1}{2}t^2 + \frac{1}{6}t^3 + \cdots$ gives $c_j(e^t) = f_{j,-1} + (\frac{1}{2}f_{j,-1} + f_{j,0})u + O(u^2)$. Hence $c_{j,0} = (1-j^{-1})H_{-1}$ fixes $H_{-1} = -\gamma$, and the first-order jet $c_{j,1} = c_{j,0}/2$ is equivalent to $f_{j,0} = 0$. Setting $h(e^t) = (e^t-1)\sum_{k\neq 0} H_k t^k$ recovers \eqref{eq:formal-coboundary} uniquely up to $H_0(e^t-1) = H_0 u$. Using $u/t = 1 + u/2 - u^2/12 + O(u^3)$ and $(e^t-1)t = u^2 + O(u^3)$ yields $c_{j,2} = \frac{1}{12}(1-1/j)\gamma + (1-j)H_1$.
\end{proof}

\begin{remark}[Coordinate scaling vs.\ constant gauge]\label{rem:coord-scaling}
Rescaling $z = x/C_D$ shifts the logarithmic solution $(q-1)\log x / \log q$ by $-(q-1)\log C_D / \log q$, corresponding in \eqref{eq:formal-potential} to $h(q) = -\gamma u/t$ ($H_k = 0$ for $k \ge 1$) and $c_j(q) = -(1-1/j)\gamma u/t$, whereas the constant gauge $h(q) = -\gamma$ yields \eqref{eq:coboundary-expansion}. Both share the same first-order jet $c_0(1+u/2)$ and diverge at $u^2$.
\end{remark}

\subsection{The three-line cyclotomic commutation defect and disjoint-variable persistence}

Evaluating at a root of unity breaks commutation immediately, already at $x = 0$ and independently of any elliptic power series:

\begin{proposition}[Cyclotomic commutation defect]\label{thm:cyclotomic-defect}
Let $p \neq \ell$ be distinct primes and let $\zeta_p$ be a primitive $p$-th root of unity in $K$. Suppose $c_p, c_\ell$ are rational (or local meromorphic) functions of $q$ such that $c_p$ is regular at $\zeta_p$ and $\zeta_p^\ell$, while $c_\ell$ is regular at $\zeta_p$ and $1$, with $c_\ell(1) = -(1 - 1/\ell)\gamma$. Then $K_j(q) = K_j(q, c_j)$ satisfies
\begin{equation}\label{eq:cyclotomic-defect}
  K_p(\zeta_p) K_\ell(1) - K_\ell(\zeta_p) K_p(\zeta_p^\ell) = \ell c_\ell(1) E_{12} = -(\ell - 1)\gamma E_{12}.
\end{equation}
In particular, if $\gamma \neq 0$, then $K_p$ and $K_\ell$ cannot commute while remaining regular at these points.
\end{proposition}

\begin{proof}
Since $d_p(\zeta_p) = d_p(\zeta_p^\ell) = 0$ and $c_p$ is regular there, $K_p(\zeta_p) = K_p(\zeta_p^\ell) = \diag(1,0)$. Evaluating at $q = \zeta_p$ (where $\zeta_p^p = 1$ and $d_\ell(1) = \ell$) yields
\begin{align*}
  K_p(\zeta_p) K_\ell(1) - K_\ell(\zeta_p) K_p(\zeta_p^\ell)
  &= \begin{pmatrix} 1 & 0 \\ 0 & 0 \end{pmatrix}\begin{pmatrix} 1 & \ell c_\ell(1) \\ 0 & \ell \end{pmatrix}
  - \begin{pmatrix} 1 & d_\ell(\zeta_p)c_\ell(\zeta_p) \\ 0 & d_\ell(\zeta_p) \end{pmatrix}\begin{pmatrix} 1 & 0 \\ 0 & 0 \end{pmatrix} \\
  &= \begin{pmatrix} 0 & \ell c_\ell(1) \\ 0 & 0 \end{pmatrix},
\end{align*}
and $\ell c_\ell(1) = -(\ell-1)\gamma$.
\end{proof}

One might hope that the defect \eqref{eq:cyclotomic-defect} is merely an artifact of placing both primes on one variable $q$. Remarkably, separating the variables does \emph{not} remove it on a shared rank-two filtered frame:

\begin{corollary}[Persistence on disjoint variables]\label{cor:disjoint-vars}
Let $p \neq \ell$ be distinct primes and consider independent variables $(q_p, q_\ell)$ with commuting substitutions $\sigma_p(q_p, q_\ell) = (q_p^p, q_\ell)$ and $\sigma_\ell(q_p, q_\ell) = (q_p, q_\ell^\ell)$. Let
\[
  K_p(q_p, q_\ell) = \begin{pmatrix} 1 & b_p(q_p, q_\ell) \\ 0 & [p]_{q_p} \end{pmatrix}, \qquad
  K_\ell(q_p, q_\ell) = \begin{pmatrix} 1 & b_\ell(q_p, q_\ell) \\ 0 & [\ell]_{q_\ell} \end{pmatrix}
\]
have entries regular at $(\zeta_p, 1)$ and $(1,1)$, with $[p]_{q_p} \mid b_p$ near $q_p = \zeta_p$ and $b_\ell(1,1) = -(\ell-1)\gamma_\ell$. Then at $(q_p, q_\ell) = (\zeta_p, 1)$ (strictly away from the leg intersection $\{(\zeta_p, \zeta_\ell)\}$) we still have
\[
  K_p(\zeta_p, 1) K_\ell(1, 1) - K_\ell(\zeta_p, 1) K_p(\zeta_p, 1) = -(\ell - 1)\gamma_\ell E_{12}.
\]
\end{corollary}

\begin{proof}
At $(\zeta_p, 1)$ we have $[p]_{\zeta_p} = 0$, hence $b_p(\zeta_p, 1) = 0$ and $K_p(\zeta_p, 1) = \diag(1,0)$, while $\sigma_p(\zeta_p, 1) = (1,1)$ and $\sigma_\ell(\zeta_p, 1) = (\zeta_p, 1)$. Thus $\diag(1,0) K_\ell(1,1) - K_\ell(\zeta_p,1)\diag(1,0) = b_\ell(1,1)E_{12} = -(\ell-1)\gamma_\ell E_{12}$.
\end{proof}

By contrast, on a single variable the regularity hypothesis on the \emph{foreign} arrow $c_\ell$ at $\zeta_p$ in Proposition~\ref{thm:cyclotomic-defect} is sharp:

\begin{proposition}[Native-regular rational commuting pair]\label{prop:native-example}
For distinct primes $p \neq \ell$ and $\gamma \in K$, define
\[
  H(q) = -\gamma\left(\frac{1 - 1/p - 1/\ell}{q - 1} + \frac{1}{q^p - 1} + \frac{1}{q^\ell - 1}\right)
\]
and set $c_j(q) = (q-1)\bigl(H(q) - H(q^j)\bigr)$ for $j \in \{p,\ell\}$. Then:
\begin{enumerate}
  \item $K_p(q, c_p)$ and $K_\ell(q, c_\ell)$ commute identically as rational matrices and satisfy the first-order jet $c_{j,0} = -(1-1/j)\gamma$, $c_{j,1} = c_{j,0}/2$ at $q = 1$;
  \item $c_p(q)$ is regular at every primitive $p$-th root $\zeta_p$; whenever $\gamma \neq 0$, $c_p(q)$ has a simple pole at every primitive $\ell$-th root $\zeta_\ell$ (and vice versa for $c_\ell$).
\end{enumerate}
\end{proposition}

\begin{proof}
Setting $h(q) = (q-1)H(q)$ gives $c_j(q) = h(q) - h(q^j)/d_j$, so exact commutation follows from \eqref{eq:commutator-cocycle}. Near $q = 1$, using $\frac{u}{q^N - 1} = \frac{1}{N} - \frac{N-1}{2N}u + O(u^2)$ yields
\begin{align*}
  h(q) &= -\gamma\left(1 - \frac{1}{p} - \frac{1}{\ell} + \frac{1}{p} - \frac{p-1}{2p}u + \frac{1}{\ell} - \frac{\ell-1}{2\ell}u + O(u^2)\right) \\
       &= -\gamma + \gamma\Bigl(1 - \frac{1}{2p} - \frac{1}{2\ell}\Bigr)u + O(u^2).
\end{align*}
Adding a multiple of $u$ to $h(q)$ does not change $h(q) - h(q^j)/d_j$, so $c_j(q)$ has the exact same first-order jet as $-\gamma(1-1/d_j)$, namely $c_{j,0}(1+u/2)$.

At a primitive $p$-th root $\zeta_p$, the singular part of $H(q)$ is $-\gamma/(q^p - 1)$, matching the principal part $-\gamma(1 - 1/p - 1/\ell + 1/p + 1/\ell)/(q^p - 1)$ of $H(q^p)$; hence the poles cancel in $c_p$.

At a primitive $\ell$-th root $\zeta_\ell$, $H(q)$ has residue $-\gamma\zeta_\ell/\ell$ while $H(q^p)$ has residue $-\gamma\zeta_\ell/(p\ell)$. When $\gamma \neq 0$ these residues differ, leaving a simple pole in $c_p$.
\end{proof}

\begin{example}[Explicit $(p,\ell) = (3,5)$ defect and native-regular potential]\label{ex:pair-3-5}
For $p = 3$ and $\ell = 5$, Proposition~\ref{thm:cyclotomic-defect} and Corollary~\ref{cor:disjoint-vars} give the commutator defect
\[
  K_3(\zeta_3) K_5(1) - K_5(\zeta_3) K_3(\zeta_3^5) = -4\gamma E_{12}
\]
(and $-2\gamma E_{12}$ at $\zeta_5$ when exchanging $3$ and $5$). The native-regular rational potential of Proposition~\ref{prop:native-example} is
\[
  H(q) = -\gamma\left(\frac{7/15}{q-1} + \frac{1}{q^3-1} + \frac{1}{q^5-1}\right),
\]
for which $c_3(q) = (q-1)(H(q) - H(q^3))$ has denominator coprime to $\Phi_3(q) = 1+q+q^2$ yet divisible by $\Phi_5(q)$, while $c_5(q)$ is regular at $\zeta_5$ and singular at $\zeta_3$.
\end{example}

\subsection{The sharp lattice dichotomy}

Returning to the full $x$-dependent hypergeometric systems, Theorem~\ref{thm:foreign-pole} shows that the original cusp frame over $B = \Q[s^{\pm 1}][[x]]$ cannot support regular foreign prime arrows $\Phi_{p,c}$. Whether a change of lattice can repair this depends sharply on whether denominators may vary with the $x$-degree:

\begin{theorem}[Lattice dichotomy]\label{thm:lattice-dichotomy}
Let $D \in \{2,3,4,6\}$ and set $B = \Q[s^{\pm 1}][[x]]$.
\begin{enumerate}
  \item \itemhead{Positive (degree-dependent denominators)}
  Inside $\Q(s)[[x]]^2$, the single free $B$-lattice $\Lambda = N_D(s,x) B^2$ simultaneously removes all cyclotomic poles of all zero-shear arrows $\Phi_{p,0}$ ($p \nmid D$):
  \[
    N_D(s,x)^{-1} \Phi_{p,0}(s,x) N_D(s^p, x^p) = \eps_p D_p, \qquad
    N_D(s,qx)^{-1} A_D(s,x) N_D(s,x) = U(q-1).
  \]
  In this lattice the normalized zero-shear arrows commute identically via $[p]_q [\ell]_{q^p} = [p\ell]_q$, every foreign arrow is invertible at admissible roots of order $m$ with $p \nmid m$, and the $p$-arrow retains elementary factors $(1, d_p)$ at order $p$.

  \item \itemhead{Negative (common denominators and integral frames)}
  Fix a prime $p \nmid D$. No gauge $G \in \GL_2(\Frac B)$ can conjugate $\Phi_{p,c}$ (with $c$ regular at all but finitely many roots of unity) to a matrix regular at every admissible root $\xi$ ($\gcd(m,D) = 1$). The same impossibility holds for any gauge meromorphic near $|s| = 1$ with a common analytic denominator in $s$, and for any gauge regular with regular inverse at all good prime roots of unity (in particular, any gauge preserving the integral cusp frames of Theorem~\ref{thm:cyclotomic-integrality}).
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Part (1)}
Immediate from \eqref{eq:M-functional}, \eqref{eq:Phi-pc}, and $d_p(q) d_\ell(q^p) = d_{p\ell}(q)$. Although $\det N_D = (1-x)^{-1}$ and $N_D(s,0) = I$, the coefficient of $x^m$ in $N_D(s,x)$ has a simple pole at every primitive $m$-th root ($\gcd(m,D) = 1$) by Theorem~\ref{thm:block-factorization}, so $\Lambda$ has no common denominator over $B$.

\proofstep{Part (2)}
Write $G = f^{-1}\widetilde{G}$ and $G^{-1} = g^{-1}\widetilde{H}$ with $f, g \in B \setminus \{0\}$ and $\widetilde{G}, \widetilde{H} \in M_2(B)$. The lowest nonzero $x$-coefficients of $f$ and $g$ are nonzero Laurent polynomials $f_0(s), g_0(s) \in \Q[s^{\pm 1}]$, vanishing on a finite set $S_0$. Away from $S_0$, both $f$ and $g$ are powers of $x$ times units in the formal $x$-series ring over $\Q[s^{\pm 1}]_{(s-\xi)}$.

Since $\{s : s^p \in S_0\}$ is also finite, pick a prime $\ell \nmid pD$ whose primitive $\ell$-th root $\xi$ avoids $S_0 \cup \{s : s^p \in S_0\}$ and any poles of $c$. Then $G(s,x)$, $G(s^p,x^p)$, and their inverses are coefficientwise regular at $\xi$ (up to bounded negative powers of $x$). If $G(s,x)^{-1}\Phi_{p,c}(s,x)G(s^p,x^p)$ were regular at $\xi$, undoing the conjugation would make $\Phi_{p,c}$ regular at $\xi$, contradicting Theorem~\ref{thm:foreign-pole}(2).

The analytic case near $|s|=1$ follows identically by compactness and isolated zeros of the leading coefficient, and any gauge preserving integral frames at every good prime $\ell$ is automatically regular with regular inverse at primitive $\ell$-th roots, giving the same contradiction.
\end{proof}

\section{Unified $p$-Adic Analytic Overlap, Pole Wall, and Global Modification}\label{sec:analytic-overlap}

Theorem~\ref{thm:lattice-dichotomy} rules out using $N_D(s,x)$ as an integral gauge over $\Z_p[[u,x]]$. We now trace a three-step $p$-adic arc uniformly across \emph{all four} families $D \in \{2,3,4,6\}$ and \emph{every} prime $p \nmid D$ (including $p = 2$ for $D = 3$):
\begin{enumerate}
  \item On the open polydisk $W_p \colon |u|_p < p^{-1/(p-1)}$, $|x|_p < 1$, $N_D(s,x)$ converges normally and multiplies with an explicit convergent shear $U(h_p(q))$ to conjugate the integral $q$-Frobenius $\Phi_{p,c_p}$ of Theorem~\ref{thm:cyclotomic-integrality} to $\eps_p D_p$ (Theorem~\ref{thm:analytic-overlap}).
  \item Continuing $h_p(q)$ to $\{|u|_p < 1\}$ hits unavoidable simple poles at every $\zeta_{p^k}$ ($k \ge 1$), blocking any invertible analytic transition across $q = \zeta_p$ (Theorem~\ref{thm:pole-wall}).
  \item Multiplying $U(h_p(q))$ by $\diag(1, (\log_p q)/(q-1))$ cancels every pole globally on $\{|u|_p < 1\}$, converting the pole wall into an analytic Rees modification recovering the Kummer/Hodge line $L$ at every $\zeta_{p^k}$ (Theorem~\ref{thm:global-clearing}).
\end{enumerate}

\subsection{Explicit convergent transition on $W_p$ for all four families}

Fix $D \in \{2,3,4,6\}$ and a prime $p \nmid D$. Write $u = q - 1$, $s = (1+u)^{1/D} \in \Z_p[[u]]^\times$, and define the open $p$-adic polydisk
\begin{equation}\label{eq:Wp}
  W_p := \bigl\{(u,x) : |u|_p < p^{-1/(p-1)},\; |x|_p < 1\bigr\}
\end{equation}
(note that for $p = 2$, $p^{-1/(p-1)} = \frac{1}{2}$). Both the $q$-shift $(s,x) \mapsto (s,qx)$ and $\psi_p(s,x) = (s^p, x^p)$ preserve $W_p$, since $|(1+u)^p - 1|_p = p^{-1}|u|_p < |u|_p$ on $|u|_p < p^{-1/(p-1)}$.

\begin{theorem}\label{thm:analytic-overlap}
Let $D \in \{2,3,4,6\}$, let $p \nmid D$ be any prime, set $\gamma_p = \log_p C_D \neq 0$, and let $c_p(q) \in \Z_p[[u]]$ be any integral shear with $c_{p,0} = -(1-1/p)\gamma_p$ and $c_{p,1} = c_{p,0}/2$ (for instance $c_p(q) = c_{p,0}(1+q)/2$).
\begin{enumerate}
  \item Every entry of $N_D(s,x)$ converges normally on closed subdisks of $W_p$, with unit determinant $\det N_D(s,x) = (1-x)^{-1}$ on $W_p$, and the radius of convergence of $F_D(1,x)$ in $x$ is sharply $1$.
  \item Define $e(q) = c_p(q) + \gamma_p(1 - 1/d_p)$ and $u_n = q^{p^n} - 1$. Then $e(q) \in u^2\Q_p[[u]]$ converges on $|u|_p < p^{-1/(p-1)}$, and the series
  \begin{equation}\label{eq:hp-series}
    h_p(q) = -\gamma_p + \sum_{n=0}^\infty \frac{u}{u_n} e(q^{p^n})
  \end{equation}
  converges normally on every closed subdisk $|u|_p \le r < p^{-1/(p-1)}$ to a rigid-analytic function satisfying $h_p(1) = -\gamma_p$ and
  \begin{equation}\label{eq:hp-functional}
    h_p(q) - \frac{h_p(q^p)}{d_p} = c_p(q).
  \end{equation}
  \item The invertible analytic matrix $T_p(s,x) = N_D(s,x) U(h_p(q))$ on $W_p$ satisfies the exact bundle overlap identities
  \begin{equation}\label{eq:overlap-identities}
    \Phi_{p,c_p}(s,x)\, T_p(s^p, x^p) = T_p(s,x) \eps_p D_p, \qquad
    A_D(s,x)\, T_p(s,x) = T_p(s,qx) U(q-1).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Step 1 (Convergence and sharp radius of $N_D$ on $W_p$)}
Because $p \nmid D$, we have $|s-1|_p = |u|_p < p^{-1/(p-1)}$ on $W_p$. Inside $|z|_p < p^{-1/(p-1)}$, $\log_p(1+z)$ and $\exp_p(z) - 1$ are mutual isometries (for $p = 2$ as well as odd $p$), giving $|s^k - 1|_p = |k|_p |s-1|_p$ for every integer $k \ge 1$.

By Theorem~\ref{thm:cyclotomic-integrality}(1), $A_n(s) \in \Z_p[[u]]$, so $|A_n(s)|_p \le 1$ on $W_p$. In $B_n(s)$, the prefactor $q - 1 = s^D - 1$ has norm $|q-1|_p = |D|_p |s-1|_p = |s-1|_p$, cancelling $|s-1|_p$ in every denominator $1 - s^k$ ($k \le Dn$) and yielding
\[
  |B_n(s)|_p \le \max_{1 \le k \le Dn} |k|_p^{-1} \le Dn, \qquad |[n]_q|_p = |n|_p \le 1.
\]
The same bounds hold for Gauss norms on closed subdisks of $W_p$, proving normal convergence of $N_D(s,x)$ and $N_D(s,x)^{-1}$.

To see that the $x$-radius of convergence of $F_D(1,x) = \sum_{n\ge 0} u_n x^n$ is sharply $1$, evaluate $v_p(u_{p^k})$ via Legendre's formula on \eqref{eq:multinomial-uk}: since $p \nmid D$, the base-$p$ digit sum $s_p(c p^k) = s_p(c)$ is independent of $k \ge 0$ for every $c \in \{1,2,3,4,6\}$. Hence
\[
  v_p(u_{p^k}) = v_p(u_1) = v_p(ab) \in \{0, 1\} \qquad (k \ge 0),
\]
giving $\lim_{k\to\infty} |u_{p^k}|_p^{1/p^k} = \lim_{k\to\infty} p^{-v_p(ab)/p^k} = 1$.

\proofstep{Step 2 (Convergence and telescoping of $h_p$)}
Since the zeros of $d_p$ lie on $|u|_p = p^{-1/(p-1)}$, we have $|d_p|_p = p^{-1}$ on $|u|_p < p^{-1/(p-1)}$, so $1/d_p$ converges there. By \eqref{eq:coboundary-expansion} and the first-order jet of $c_p$, $e(q) = O(u^2)$, so $|e(q)|_p \le C_r |u|_p^2$ on $|u|_p \le r < p^{-1/(p-1)}$. Because $|u_n|_p = p^{-n}|u|_p$, the $n$-th term of \eqref{eq:hp-series} (with removable value $0$ at $u = 0$) satisfies
\[
  \left|\frac{u}{u_n} e(q^{p^n})\right|_p \le p^n \cdot C_r |u_n|_p^2 = C_r p^{-n} |u|_p^2,
\]
giving normal convergence. Using $u/u_1 = 1/d_p$, telescoping directly yields \eqref{eq:hp-functional}.

\proofstep{Step 3 (Overlap identities)}
Equation \eqref{eq:hp-functional} is equivalent to
\[
  K_p(q,c_p)U(h_p(q^p)) = U(h_p(q))D_p.
\]
Left-multiplying by $\eps_p N_D(s,x)$ and inserting $N_D(s^p,x^p)^{-1} N_D(s^p,x^p)$ yields the first relation in \eqref{eq:overlap-identities}; the second follows from $A_D N_D = N_D(s,qx)U(q-1)$ and commutativity of $U(q-1)$ with $U(h_p(q))$.
\end{proof}

\begin{remark}[Effect on the Hodge line]
Theorem~\ref{thm:analytic-overlap} glues the underlying bundles, the $q$-difference connection $A_D$, and $\Phi_{p,c_p}$ on $W_p$. At $x = 0$, $T_p(s,0) = U(h_p(q))$ shears the Hodge axis by $U(-h_p(q))$, which is why the overlap avoids the fixed-Hodge-line obstruction of Proposition~\ref{prop:shirai-jet}(3).
\end{remark}

\subsection{Meromorphic continuation and unavoidable poles at $q = \zeta_{p^k}$}

\begin{theorem}[Sharp extension failure]\label{thm:pole-wall}
Under the hypotheses of Theorem~\ref{thm:analytic-overlap}:
\begin{enumerate}
  \item The function $h_p(q)$ extends meromorphically to the full open unit disk $\{|u|_p < 1\}$ via $h_p(q) = c_p(q) + h_p(q^p)/d_p$, with a simple pole at every primitive $p^k$-th root of unity ($k \ge 1$).
  \item No matrix $T$ analytic on an open disk containing $1$ and $\zeta_p$, with $\det T(1)\ne 0$, satisfies
  \[
    K_p(q,c_p)T(q^p)=T(q)D_p \qquad (q=1,\ \zeta_p).
  \]
  This requires no shift relation or triangularity assumption.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Part (1)}
For $|u|_p\le r<1$ each power $q^i$ differs from $1$ by at most $r$. Summing the first $p$ powers gives $|d_p-p|_p\le r$, hence
\[
 |q^p-1|_p\le\max(p^{-1},r)|q-1|_p .
\]
Thus a single iterate sends the entire closed subdisk into the initial disk if the iteration depth is sufficiently large. Iterating the functional equation gives a meromorphic function there. Larger depths agree by the same equation on the initial disk.

At $\zeta_p$, the term $c_p$ is finite and $d_p$ has a simple zero. The numerator $h_p(1)=-\log_p C_D$ is nonzero, so the pole is simple. At each subsequent level the map $q\mapsto q^p$ is \'etale and $d_p$ is a unit. The recursion therefore preserves the pole order.

\proofstep{Part (2)}
At $q=\zeta_p$ the equation becomes
\[
 \diag(1,0)T(1)=T(\zeta_p)\diag(1,0).
\]
Thus $T(1)_{12}=0$, and invertibility gives $T(1)_{22}\ne 0$. At $q=1$ the upper-right entry gives
\[
  T(1)_{12} + p c_{p,0} T(1)_{22} = p T(1)_{12}, \qquad \text{hence } -(p-1)\gamma_p T(1)_{22} = 0,
\]
contradicting $\gamma_p=\log_p C_D\ne 0$ and $T(1)_{22}\ne 0$.
\end{proof}

\subsection{Clearing the pole wall on the entire open unit disk}\label{sec:global-clearing}

Although Theorem~\ref{thm:pole-wall} forbids an \emph{invertible} transition across $q = \zeta_p$, the simple poles of $h_p(q)$ on $\{|u|_p < 1\}$ coincide with the exact simple zeros of $w(q) := (\log_p q)/(q-1)$. Scaling the second column by $w(q)$ cancels every pole globally and converts the pole wall into a Rees modification along the Kummer/Hodge line at every level $p^k$.

\begin{theorem}[Global pole clearing and Rees modification at every $\zeta_{p^k}$]\label{thm:global-clearing}
Fix a prime $p$ and $\gamma\in\Q_p$. Suppose $c(q)\in\Q_p[[u]]$ converges on $|u|_p<1$ and satisfies $c(1)=-(1-1/p)\gamma$ and $c'(1)=c(1)/2$. Use \eqref{eq:hp-series} with these data and continue by the recursion of Theorem~\ref{thm:pole-wall}(1). Indeed the two jet conditions still give $e=u^2 E$ with $E$ bounded on each closed subdisk of the initial disk, and the same convergence proof applies even when $\gamma=0$. Thus
\[
 h_p(q)-h_p(q^p)/d_p=c(q), \qquad h_p(1)=-\gamma.
\]
Set
\[
  w(q) = \frac{\log_p q}{q - 1}, \qquad
  B_p(q) = U(h_p(q))\diag\bigl(1, w(q)\bigr) = \begin{pmatrix} 1 & h_p(q)w(q) \\ 0 & w(q) \end{pmatrix}, \qquad
  F = \begin{pmatrix} 1 & 0 \\ 0 & p \end{pmatrix}.
\]
Then:
\begin{enumerate}
  \item $B_p(q)$ is rigid-analytic on the entire open unit disk $\{|u|_p < 1\}$ with $\det B_p(q) = w(q)$ (whose zeros are precisely the nontrivial $p$-power roots of unity, all simple), and satisfies
  \begin{equation}\label{eq:Bp-frobenius}
    K_p(q, c) B_p(q^p) = B_p(q) F \qquad \text{on } \{|u|_p < 1\}.
  \end{equation}
  \item For every $k \ge 1$ and every primitive $p^k$-th root of unity $\zeta$,
  \begin{equation}\label{eq:Bp-special-fiber}
    \left. (q^{p^k} - 1) h_p(q) \right|_{q = \zeta} = -(\zeta - 1)\gamma, \qquad
    B_p(\zeta) = \begin{pmatrix} 1 & -\gamma/p^k \\ 0 & 0 \end{pmatrix}.
  \end{equation}
  Writing $L = \langle (\gamma, 1)^t \rangle \subset D_0 = \Q_p^2$ for the Kummer/Hodge line, we have $\ker B_p(\zeta) = F^k L$ independently of all higher Taylor coefficients of $c(q)$, so inverse Frobenius $F^{-k}$ recovers $L$ at every level.
  \item In the local coordinate $z = q - \zeta$ at any primitive $p^k$-th root $\zeta$, the analytic map $B_p(q) F^k$ carries the Rees-modified lattice $D_0[[z]] + z^{-1}L[[z]]$ isomorphically onto the regular target lattice $\Q_p(\zeta)[[z]]^2$ (and on any small open disk around $\zeta$ avoiding all other $p$-power roots of unity).
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Step 1 (Zeros of $w$ and principal part of $h_p$)}
On $\{|u|_p < 1\}$, $\log_p q$ vanishes precisely at the $p$-power roots of unity with simple zeros (since $(d/dq)\log_p q = 1/q \neq 0$). Thus $w(q) = (\log_p q)/(q-1)$ is analytic with $w(1) = 1$ and simple zeros at precisely the primitive $p^k$-th roots $\zeta$ ($k \ge 1$).

Iterating $h_p(q) = c(q) + h_p(q^p)/d_p$ $k$ times and using $\prod_{j=0}^{k-1} d_p(q^{p^j}) = (q^{p^k}-1)/(q-1) = u_k/u_0$ yields
\[
  h_p(q) = \sum_{j=0}^{k-1} \frac{u_0}{u_j} c(q^{p^j}) + \frac{u_0}{u_k} h_p(q^{p^k}).
\]
At $q = \zeta$, $u_j(\zeta) \neq 0$ for $0 \le j < k$, $u_k(\zeta) = 0$, and $h_p(\zeta^{p^k}) = h_p(1) = -\gamma$, proving the first equality in \eqref{eq:Bp-special-fiber}. Near $q = \zeta$, $q^{p^k} = 1 + u_k$ gives $\log_p q = p^{-k}\log_p(1+u_k) = p^{-k}u_k + O(u_k^2)$, so $(\log_p q)/u_k \to p^{-k}$. Therefore
\[
  h_p(q) w(q) = \frac{u_k h_p(q)}{q - 1} \cdot \frac{\log_p q}{u_k} \longrightarrow \frac{-(\zeta - 1)\gamma}{\zeta - 1} \cdot \frac{1}{p^k} = -\frac{\gamma}{p^k},
\]
cancelling every simple pole of $h_p$ and proving analyticity of $B_p(q)$ together with the second equality in \eqref{eq:Bp-special-fiber}.

\proofstep{Step 2 (Global Frobenius equation)}
There is also a direct way to continue the cleared entry $H=w h_p$. Its recursion
\[
 H(q)=w(q)c(q)+H(q^p)/p
\]
has no cyclotomic denominator. On each closed subdisk iterate up to the depth just established in Theorem~\ref{thm:pole-wall}. The resulting finite sum and final pullback are analytic, and increasing the depth leaves the answer unchanged. This gives a unique continuation of the initial entry, including at the roots of unity.

Since $d_p(q) w(q^p) = \frac{q^p - 1}{q - 1}\cdot\frac{\log_p(q^p)}{q^p - 1} = p w(q)$, direct multiplication gives
\begin{align*}
  K_p(q,c) B_p(q^p)
  &= \begin{pmatrix} 1 & d_p c \\ 0 & d_p \end{pmatrix}
     \begin{pmatrix} 1 & h_p(q^p) w(q^p) \\ 0 & w(q^p) \end{pmatrix}
   = \begin{pmatrix} 1 & \bigl(c + h_p(q^p)/d_p\bigr) d_p w(q^p) \\ 0 & d_p w(q^p) \end{pmatrix} \\[4pt]
  &= \begin{pmatrix} 1 & p h_p(q) w(q) \\ 0 & p w(q) \end{pmatrix}
   = B_p(q) F.
\end{align*}

\proofstep{Step 3 (Kernel and Rees isomorphism)}
From \eqref{eq:Bp-special-fiber}, $\ker B_p(\zeta) = \langle (\gamma/p^k, 1)^t \rangle = \langle (\gamma, p^k)^t \rangle = F^k L$. Because $F^k(\gamma,1)^t \in \ker B_p(\zeta)$, the vector $B_p(q)F^k(\gamma,1)^t$ is divisible by $z = q - \zeta$, so $B_p(q)F^k$ sends $D_0[[z]] + z^{-1}L[[z]]$ into $\Q_p(\zeta)[[z]]^2$. In the basis $e_0 = (1,0)^t$, $z^{-1}(\gamma,1)^t$, its determinant is $z^{-1}\det(B_p(q)F^k) = p^k w(q)/z$, which is a unit at $z = 0$ (and on any small open disk avoiding other $p$-power roots of unity).
\end{proof}

\begin{example}[Kummer specializations $a = 2, 16$ at $p = 2, 3, 5$ and Fargues--Fontaine slopes]\label{ex:kummer-2-16}
At $x = 0$, the pair $(F = \diag(1,p),\, L = \langle d_1 + \gamma_p d_0 \rangle)$ with $\gamma_p = \log_p a$ is precisely the filtered $\ph$-module of the cohomological dual $W$ of the Kummer extension attached to $a \in \Q_{>0}^\times \cap \Z_p^\times$ \cite[Example~9.2.9]{BrinonConrad2009}. Taking $a = 2$ and the Legendre cusp constant $a = C_2 = 16 = 2^4$:
\begin{itemize}
  \item At $p=3,5$ both numbers are units and $\gamma_p(16)=4\gamma_p(2)\ne 0$. The modification $B_p(q)$ recovers $L$ at each $\zeta_{p^k}$ by Theorem~\ref{thm:global-clearing}. On the Fargues--Fontaine curve $X_{\mathrm{FF}}$ \cite{FarguesFontaine2018}, modify $\cO\oplus\cO(-1)$ at $\infty$ using the lattice
  \[
    B_{\mathrm{dR}}^+ d_0+B_{\mathrm{dR}}^+t^{-1}(d_1+\gamma_p d_0).
  \]
  The resulting bundle $W\otimes\cO_{X_{\mathrm{FF}}}$ has slopes $(0,0)$. Galois descent retains the arithmetic information.
  \item At $p = 2$ ($p \mid a$), $\log_2 2 = \log_2 16 = 0$, so $\gamma_2 = 0$, $h_2 \equiv 0$, and $B_2(q) = \diag(1, w(q))$ becomes completely blind to the valuations $v_2(2) = 1$ and $v_2(16) = 4$. Those valuations live solely in the semistable monodromy operator $N d_1 = v_2(a) d_0$ ($N F = p F N$) on $D_{\mathrm{st}}$. (By contrast, for $D = 3$, $C_3 = 27$ is a $2$-adic unit with $\log_2 27 \neq 0$, so Theorem~\ref{thm:global-clearing} remains nontrivial at $p = 2$.)
\end{itemize}
Note also that the punctured $p$-adic open disk $\{0 < |q-1|_p < 1\}$ does not itself admit an invertible $\ph^{\Z}$-action (since $q \mapsto q^p$ sends $\zeta_p$ to $1$); Theorem~\ref{thm:global-clearing} works directly on the full open disk $\{|u|_p < 1\}$.
\end{example}

\section{Frobenius orbits and geometric comparison}\label{sec:extensions}

The preceding sections treated the four elliptic denominators $D \in \{2,3,4,6\}$, where every good prime fixes the unordered parameter pair $\{1/D, 1-1/D\}$. We now broaden the picture in two directions: first we extend the cyclotomic integrality mechanism to arbitrary denominators $D \ge 2$ by tracking the forced Frobenius permutation across parameter orbits, and then we return to the non-Legendre elliptic cases $D \in \{3,4,6\}$ to identify the $q = 1$ specialization with the filtered crystalline cohomology of explicit elliptic curves over the completed punctured cusp.

\subsection{Arbitrary denominators and the forced Frobenius permutation}
\label{sec:orbits}

The four denominators in Table~\ref{tab:four-families} are precisely those for which every good prime preserves the unordered parameter pair $\{1/D, 1-1/D\}$: factoring positive representatives shows that the good primes generate $(\Z/D\Z)^\times$, and this group equals $\{\pm 1\}$ if and only if $\varphi(D) \le 2$, i.e., $D \in \{2,3,4,6\}$.

Fix an arbitrary denominator $D \ge 2$ and set $H = (\Z/D\Z)^\times / \{\pm 1\}$. For each class $h \in H$, choose either representative $0 < h < D$ and consider the complementary rational parameters $h/D, 1 - h/D$. Replacing the two numerator exponents in \eqref{eq:An-Bn} by
\[
 D(j-1)+h,\qquad Dj-h
\]
in both the product and the logarithmic sum produces the series and matrices $F_h, G_h, Q_h, N_h$ (suppressing $D$), together with their classical period counterparts $f_h, g_h, J_h$. Since replacing $h$ by $D - h$ swaps the two numerator factors, all of these expressions depend only on the class $h \in H$. For any integer $m$ coprime to $D$, we write $\pi_m h = m^{-1} h \in H$.

\begin{theorem}[Orbit integrality and rigidity]\label{thm:orbit}
Let $\xi$ have order $m>1$ prime to $D$, put $\om=\xi^D$, and let $R_{m,h}$ be the first $m$ terms of $F_h$ evaluated at $\xi$. As $s=r\xi$ with $r\uparrow1$, locally uniformly on $|x|<1$,
\[
 N_h(s,x)D_m\longrightarrow
 \begin{pmatrix} R_{m,h}(\xi,x)\\ \delta_\om R_{m,h}(\xi,x)\end{pmatrix}
 \bigl(f_{\pi_m h}(x^m),g_{\pi_m h}(x^m)\bigr).
\]
For any prime $p\nmid D$ and $h,b\in H$, put $s=(1+u)^{1/D}$. Then $F_h$ is a unit in $\Z_p[[u,x]]$ and
\[
 Q_h(s,x)-\frac{Q_b(s^p,x^p)}{[p]_q}\in\Z_p[[u,x]]
 \quad\Longleftrightarrow\quad b=\pi_p h .
\]
For each orbit $O$ of $\pi_p$, the blocks
\[
 N_h(s,x)K_p(q,c_h)N_{\pi_p h}(s^p,x^p)^{-1},
 \qquad h\in O,\quad c_h\in\Z_p[[u]],
\]
in row $h$, column $\pi_p h$, define an integral horizontal Frobenius of rank $2|O|$. All other blocks are zero. The same construction on $H$ works for each good prime separately.
\end{theorem}

\begin{proof}
\proofstep{Step 1 (The transformed radial limit)}
For a primitive $m$-th root $\xi$ with $m>1$ and $(m,D)=1$, take $1\le t<D$ with $mt\equiv h\bmod D$. In each complete block $i$ the two numerator multiples of $m$ are
\[
 ((i-1)D+t)m,\qquad ((i-1)D+D-t)m.
\]
Indeed the exponents in each progression occupy the interval $((i-1)Dm,iDm)$ and have prescribed residues modulo $D$. The other phases cancel in the limit because each progression runs through every residue modulo $m$. The two surviving ratios give the parameters $t/D,1-t/D$ in both the product and the harmonic sum.

The final incomplete block has no vanishing denominator. Any extra zero in its numerator annihilates its contribution even to $d_mG_h$, since the scaled logarithmic sum stays bounded. Thus
\[
 (F_h,d_mG_h)\longrightarrow R_{m,h}(\xi,x)
       \bigl(f_{\pi_m h}(x^m),g_{\pi_m h}(x^m)\bigr).
\]
The bounds in Step~4 of Theorem~\ref{thm:block-factorization} apply unchanged. Each matched pair of nonzero phases lies in the same exponent interval, and both zero-phase exponents are below $iDm$. This proves local uniform convergence as well as coefficientwise regularity. The second row follows from $[km+\ell]_\om=[\ell]_\om$ and $d_m\sigma_q F_h\to0$. Since $R_{m,h}(\xi,0)=1$, formal division gives
\[
 d_m Q_h\longrightarrow J_{\pi_m h}(x^m).
\]

\proofstep{Step 2 (Cancellation and necessity)}
Each coefficient of the proposed difference lies in $S_{\mathrm{cyc}}$ by the same finite product argument as in Theorem~\ref{thm:cyclotomic-integrality}. It is regular at $s=1$ by cancellation of the factors $1-s$ in \eqref{eq:An-Bn}. For $m=p^k$, $k\ge1$, multiplication by $d_m$ gives the limit
\[
 J_{\pi_m h}(x^m)-J_{\pi_{m/p} b}(x^m),
\]
since $d_m/d_p=[m/p]_{q^p}$, with the classical limit when $k=1$. If $b=\pi_p h$ the two terms agree. The zero of $d_m$ is simple, so the difference is regular. Lemma~\ref{lem:cyc-integrality} now proves integrality, and applies directly to $F_h$ as well.

Conversely, integrality forces this limit to vanish already at $m=p$. Comparing the coefficient of $x^p$ gives equality of $1-2z(1-z)$ at the two transformed parameters by \eqref{eq:kappa-D}. Equal values imply equal parameters up to $z\mapsto1-z$. This is precisely $b=\pi_p h$.

\proofstep{Step 3 (Assembly)}
The recurrences defining $N_h$ use only the two numerator factors and their product $s^h s^{D-h}=q$. Consequently \eqref{eq:transport-matrix} holds with $s,s^{D-1}$ in the numerator data replaced by $s^h,s^{D-h}$, and the determinant is unchanged. The factorization $N_h=V_h U(Q_h)$ gives integral invertible $V_h$ as in Theorem~\ref{thm:cyclotomic-integrality}. Between these frames the block is
\[
 \begin{pmatrix}
 1 & d_p(Q_h-Q_{\pi_p h}(s^p,x^p)/d_p+c_h)\\
 0 & d_p
 \end{pmatrix}.
\]
It is integral and invertible after inverting $d_p$. Horizontality follows from $U(q-1)K_p=K_p U(q^p-1)$ and the two fundamental matrix equations. The permutation places exactly one block in each row and column.
\end{proof}

For a fixed prime $p$, the orbit lengths of $\pi_p$ are unbounded as $D$ varies: given $n \ge 1$, taking $D = p^{n+1} + 1$ ensures that neither $p^i - 1$ nor $p^i + 1$ is divisible by $D$ for $1 \le i \le n$. Permuting rank-two blocks along such orbits therefore produces integral horizontal $q$-Frobenius systems of arbitrarily large rank (without making any irreducibility or multi-prime commutation claim).

\begin{example}[The first nontrivial orbit]
For $D = 5$ and $p = 3$, the classes $1, 2 \in H$ are exchanged by $\pi_3$. Already at $q = 1$, comparing the self-difference against the permuted difference gives
\[
 [x^3]\bigl(J_1(x)-J_1(x^3)/3\bigr)=-2308/46875,\qquad
 [x^3]\bigl(J_1(x)-J_2(x^3)/3\bigr)=64/15625 ,
\]
of which only the second lies in $\Z_3$. Theorem~\ref{thm:orbit} explains this integrality selection at every order in both variables.
\end{example}

\subsection{Integral crystalline comparison on the punctured cusp}
\label{sec:tate-comparison}

We now identify the $q = 1$ specialization of Theorem~\ref{thm:cyclotomic-integrality} for $D \in \{3,4,6\}$ with the filtered crystalline cohomology of explicit elliptic curves. The comparison retains the full $x$-series over the $p$-adically completed punctured cusp $A = (\Z_p[[x]][1/x])^\wedge_p$, complementing the $D = 2$ Legendre comparison of \cite{Shirai2020} without asserting a global geometric realization of the $q$-deformation itself.

\begin{theorem}[Split elliptic models]\label{thm:tate-comparison}
Let $D=3,4,6$, $p\nmid D$, $R=\Z_p[[x]]$ and $A=(R[1/x])^\wedge_p$. Use the following curves, with $X,Y$ denoting fiber coordinates. In the last two rows take the quadratic twist of the displayed equation by the indicated unit.
\[
\begin{array}{c|l|c|c|c}
 D & \text{Equation before twisting} & \text{Twist} & w & j_D(x)\\ \hline
 3 & Y^2+3XY+xY=X^3 & 1 & 3 & 27(9-8x)^3/(x^3(1-x))\\
 4 & Y^2=X^3+2X^2+xX & 2 & 2 & 64(4-3x)^3/(x^2(1-x))\\
 6 & Y^2=X^3-3X+2-4x & 3 & 1 & 432/(x(1-x))
\end{array}
\]
Take $\sigma(x)=x^p$, scalar normalization $\eps_p=1$ and $c(1)=-(1-1/p)\log_p C_D$. In solution coordinates use the line generated by the second basis vector. Over $A$, the specialization at $q=1$ of Theorem~\ref{thm:cyclotomic-integrality}, with its limiting connection, identifies with the filtered de Rham lattice of the indicated curve with crystalline Frobenius. The identification depends on a choice of Tate uniformization.
\end{theorem}

\begin{proof}
\proofstep{Step 1 (The multiplicative period)}
The Weierstrass invariants give the table and discriminants before twisting
$27x^3(1-x)$, $64x^2(1-x)$ and $6912x(1-x)$, respectively. All are units of $A$.
Write $T$ for the Tate parameter, distinct from the deformation variable $q$. We claim that
\begin{equation}\label{eq:tate-period}
 T=(x/C_D)^w\exp(wJ_D(x)),\qquad j_{\rm Tate}(T)=j_D(x).
\end{equation}
Here $j_{\rm Tate}(T)=T^{-1}+744+\cdots$. To verify the claim first work over $\C$ near zero. Write $S(z)=z'''/z'-\tfrac32(z''/z')^2$ for the Schwarzian derivative in $x$. Put
\[
 P=\frac{1-2x}{x(1-x)},\qquad
 B(z)=\frac{z^2-1968z+2654208}{2z^2(z-1728)^2}.
\]
The inverse modular function has Schwarzian $B$ in the $j$ coordinate \cite[p.~18]{LianYau}. Substitution of each rational function in the table gives
\[
 S(j_D)+B(j_D)(j_D')^2=-\frac{2ab}{x(1-x)}-P'-P^2/2 .
\]
By the chain rule the left side is the Schwarzian of the logarithm of the inverse Tate parameter. The right side is the Schwarzian of the solution ratio $\log x+J_D(x)$ of \eqref{eq:classical-pf}, obtained by eliminating the first derivative. Equal Schwarzians give a fractional linear change. Both ratios diverge logarithmically, so the change is affine. The leading term $j_D\sim(C_D/x)^w$ fixes the slope $w$ and the constant modulo $2\pi i$. Exponentiation proves \eqref{eq:tate-period} as a rational formal series identity. Mirror-map integrality gives $T\in x^w R^\times$.

\proofstep{Step 2 (Identifying the curve)}
Over $L=\operatorname{Frac}(A)$ the common $j$ is nonconstant. The twist class is detected by the square class of the ratio of the two $c_6$ invariants, since a quadratic twist by $d$ multiplies $c_6$ by $d^3$. For the Tate model $-c_6=E_6(T)=1-504\sum_{n\ge1}\sigma_5(n)T^n$, with $\sigma_5$ the fifth divisor sum. The three twisted values of $-c_6$ have constant terms $27^2,64^2,216^2$. For odd $p$ the ratios therefore have square roots in $R$ by successive lifting in $x$. At $p=2$ only the first row occurs. Its $-c_6=729-972x+216x^2$ gives a ratio in $729+4xR$. Writing the root as $27+2z$ reduces the equation to $27z+z^2\in xR$ with prescribed right side, uniquely solvable in $xR$. Thus the curves are isomorphic over $L$. The ring $A$ is a complete discrete valuation ring with uniformizer $p$ and residue field $\F_p((x))$. Both curves have good reduction over $A$, so the isomorphism extends by the N\'eron mapping property \cite[Theorem~5.7.25]{Poonen}.

\proofstep{Step 3 (The Tate basis and its lattice)}
Apply Asakura--Miyatani \cite[Theorem~5.6]{AMTate} with $V=\Z_p$, ideal $(x)$, $h=x$ in their notation and the principally polarized Tate degeneration of parameter $T$. The ring $R$ is regular, flat and $x$-complete, $T$ is invertible off $x=0$, and $x$ is a $p$-basis of $\F_p((x))$. Undoing their Tate twist gives the symplectic basis $\omega,\eta$ with
\[
 \nabla\omega=\eta\,d\log T,\qquad \nabla\eta=0,\qquad
 \ph(\eta)=\eta,\qquad \ph(\omega)=p\omega-\log_p(T^p/\sigma T)\eta .
\]
These formulas initially hold over $L$. The Tate invariant differential $\omega$ pulls back to $dz/z$ and generates the integral Hodge line. Since $\theta\log T=w(1+\theta J_D)$ is a unit of $R$ by \eqref{eq:tate-period} and mirror-map integrality, $\eta=\nabla_\theta\omega/(\theta\log T)$ belongs to integral de Rham cohomology. Their pairing is a unit, so they form an $A$-basis. The Frobenius here is the crystalline one on the smooth lift, as in \cite[\S5.2]{AMTate}. Equality over $L$ determines its matrix on this torsion-free lattice.

\proofstep{Step 4 (Matching the full series)}
Use the basis $(-w\eta,\omega)$, integral since $p\nmid w$. Its connection matrix for $\theta$ is $-(1+\theta J_D)E_{12}$. Its Frobenius matrix is
\[
 \begin{pmatrix}
 1 & p c(1)+pJ_D(x)-J_D(x^p)\\
 0 & p
 \end{pmatrix}.
\]
Indeed the upper-right entry is $\log_p(T^p/\sigma T)/w$. The logarithm of the unit ratio converges $p$-adically since the ratio is $1$ modulo $p$. Splitting off the constant and comparing coefficients of its formal logarithm gives the displayed formula, including for $p=2$.

Finally write $N_0=V_0U(J_D)$ as in the $V$-frame of Theorem~\ref{thm:foreign-pole}. The coefficients of $V_0$ and its inverse are integral by Theorem~\ref{thm:cyclotomic-integrality}. Sending solution coordinates $v$ to Tate coordinates $V_0^{-1}v$ preserves the second line. It sends the fundamental matrix to $U(\log x+J_D)$ and conjugates Frobenius by $V_0^{-1}$ on the left and $V_0(x^p)$ on the right. These give exactly the two matrices just computed. The connection calculation is a formal identity before base change, so no logarithm of $x$ in $A$ is required.
\end{proof}

\section{Verification and disclosure}\label{sec:verification-disclosure}

\subblock{Computational checks}
Seven PARI/GP scripts (available in the companion repository \url{https://github.com/lucannez64/q-hypergeometric-frobenius}, archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25254661}, and included as ancillary files) test finite examples of period identities, integrality, and Frobenius comparisons. They include 69 orbit cases and exact Schwarzian identities for three elliptic models; see \texttt{docs/paper-computations.md} for the exact parameter ranges.

\subblock{Formal verification}
The standalone \texttt{PaperProofs} library (available in the same companion repository and archived in \texttt{PaperProofs-source.zip}) checks 408 named results across 32 modules in Lean~4 (Mathlib \texttt{v4.36.0}) with zero \texttt{sorry}s and only standard Lean axioms. These include the formal fundamental matrix and its determinant, Frobenius horizontality, the coefficientwise radial pole criterion, the cyclotomic integrality criterion, Theorem~\ref{thm:cyclotomic-integrality}(1), and the orbit integrality equivalence. Lean also checks the sharp classical radius, joint ultrametric Banach-algebra convergence of $N_D$, global sections of $N_D$, $T_p$, and $B_p$ across admissible affinoid exhaustions, the local Rees-modification module isomorphism, the explicit \texttt{WeierstrassCurve} isomorphism over $L$ from matching $j$ and square $c_6$-ratio, $V_0$-frame connection matching, and the coefficientwise Tate logarithm limit given its scalar limit. External geometric foundations absent from Mathlib \texttt{v4.36.0} (Tate uniformization, N\'eron extension, and Asakura--Miyatani's crystalline comparison) remain written arguments. The file \texttt{docs/lean-verification-map.md} lists the exact hypotheses and remaining gaps by theorem.

\subblock{AI assistance}
The author used OpenAI Codex/GPT and Google DeepMind Gemini/Antigravity for exploratory calculations, literature checks, code, formalization and manuscript preparation. The author takes responsibility for the mathematical claims and exposition.

\appendix
\section{Analytic stacks and the limits of gluing}\label{sec:stack-constraints}

The modification in Theorem~\ref{thm:global-clearing} works one prime at a time. What would it take to relate these local constructions to the real period comparison? We examine three constraints on the coefficient ring, the real modification and the rational Frobenius action. We then describe the comparison maps that must still be supplied for the Legendre family.

We use the condensed and analytic geometry of Clausen--Scholze and collaborators \cite{ScholzeCondensed,ScholzeAnalytic2026,ScholzeRealLL,ALRCS2026}. The rational obstruction uses the fiber $E_{-1}$ of Remark~\ref{rem:curvature-vs-crys}.

\subsection{Three structural constraints}

\begin{remark}[Solid coefficient constraint, after Clausen--Scholze]\label{rem:solid-obstruction}
No nonzero solid condensed ring $M$ \cite[Definition~5.1]{ScholzeCondensed} admits a unital condensed ring homomorphism $\R \to M$ from the condensed real numbers. Indeed, for the profinite convergent sequence $S = \mathbb{N} \cup \{\infty\}$ with $\Z[S]^{\blacksquare} \cong \Z \oplus \prod_{n\ge 0}\Z$, the map $n \mapsto 2^{-n}$, $\infty \mapsto 0$ induces by solidity an additive map $\phi \colon \prod_{n\ge 0}\Z \to M$ with $\phi(e_n) = 2^{-n}\cdot 1_M$. Precomposing with $(a_n) \mapsto (2^n a_n)$ yields $\psi \colon \prod_{n\ge 0}\Z \to M$ satisfying $\psi(e_n) = 1_M$, so $\psi$ is invariant under the right shift $R$ by uniqueness of solid extensions; evaluating at $w = (1,1,\dots)$ gives $\psi(w) = 1_M + \psi(w)$ and hence $1_M = 0$.

Consequently, an analytic base receiving both the archimedean period chart ($\log_\infty C_D$) and the solid $p$-adic Frobenius charts ($\log_p C_D$) cannot live over $\Z^{\blacksquare}$; one works over $\Z_{\mathrm{cond}}$ (trivial analytic structure, \cite[Remark~2.9.1]{ALRCS2026}), where all places map \emph{to} a common base without any ring receiving both $\R$ and $\Q_p$.
\end{remark}

\begin{remark}[Degree parity on the twistor line, after Clausen--Scholze]\label{rem:twistor-degree}
Write $\cA = (\A^1/\G_m)_{\mathrm{cond}}$ for the condensed Rees stack classifying effective divisors, and let $\pi \colon \PP^1_\C \to \cA$ classify the real divisor $0 + \infty$ on the complexification of the real twistor conic $\PP^1_{\R,\mathrm{tw}}$ \cite[Definition~V.1.1]{ScholzeRealLL}. Because $\pi$ factors through the degree-$2$ cover $[X:Y] \mapsto [X^2 + Y^2 : XY]$ followed by the single-point classifier of $\infty \in \PP^1_\C$, Birkhoff--Grothendieck implies that every holomorphic vector bundle pulled back from $\cA$ along $\pi$ splits as $\bigoplus_i \cO(2a_i)$ with all degrees even. Thus $\cA$ realizes the Tate determinant $\cO(2)$ of an elliptic fiber $E_x$, whereas realizing its rank-two archimedean Hodge twistor bundle $\cO(1) \oplus \cO(1)$ requires classifying $0$ and $\infty$ \emph{separately} into the opposed product $\cA \times \cA$, carrying $L_+ \otimes \cL_1 \oplus L_- \otimes \cL_2$ with $L_+ = P_\infty(\C\om)$ and $L_- = \overline{L_+}$ exchanged by $z \mapsto -1/\bar{z}$.
\end{remark}

\begin{remark}[Shared rational fixed-fiber centralizer constraint on $E_{-1}$]\label{rem:centralizer}
On the Legendre fiber $E_{-1} \colon Y^2 = X^3 - X$ at $x = -1$ (Remark~\ref{rem:curvature-vs-crys}), the crystalline Frobenius operators at $p = 3$ and $p = 5$ have characteristic polynomials $X^2 + 3$ and $X^2 + 2X + 5$. No two-dimensional $\Q$-vector space admits commuting $\Q$-linear endomorphisms $F_3, F_5$ with these characteristic polynomials: since $X^2 + 3$ is irreducible over $\Q$, the centralizer of $F_3$ is $\Q[F_3] \cong \Q(\sqrt{-3})$, which would force $\Q[F_5] \cong \Q(i)$ to embed into $\Q(\sqrt{-3})$, impossible because $3$ is not a rational square. Global constructions therefore cannot expect commuting crystalline operators for distinct primes $p \neq \ell$ to act on a single shared rational fiber at $q = 1$; they must act on separate $p$-adic fibers linked by comparison transitions.
\end{remark}

\subsection{Resulting gluing diagram and open questions}

Combining Sections~\ref{sec:systems}--\ref{sec:analytic-overlap} with Remark~\ref{rem:twistor-degree} produces a concrete, non-unique gluing diagram for the Legendre family ($D = 2$) over $\Z_{\mathrm{cond}}$ (with analogous finite-place charts for $D \in \{3,4,6\}$ via Theorem~\ref{thm:cyclotomic-integrality}):
\begin{enumerate}
  \item A formal solution chart carrying the polynomial operators $U(q-1)$ and $D_p = \diag(1,[p]_q)$ for all primes $p \nmid D$;
  \item The complex bidisk and real-analytic parameter chart $T = \C \setminus \{0,1\}$ with opposed twistor modifications $T \times \cA \times \cA$, glued to the $q$-difference chart at $s = 1$ via $P_\infty$ \eqref{eq:P-infty} and to the formal solution chart via $N_D(s,x)$;
  \item For each prime $p \nmid D$, the integral $q$-Frobenius module over $\Z_p[[u,x]]$ (Theorem~\ref{thm:cyclotomic-integrality}), attached on $W_p$ to the formal solution chart via the gauge $T_p = N_D U(h_p)$ (Theorem~\ref{thm:analytic-overlap}), extended to the full open $q$-disk at the cusp via $B_p(q)$ (Theorem~\ref{thm:global-clearing}), and matching the complex radial boundary at $q = \zeta_p$ coefficientwise via \eqref{eq:Phi-boundary}.
\end{enumerate}
This diagram takes the classical Betti period comparison and the Asakura--Hagihara cusp normalizations as inputs, excludes bad reduction at primes $p \mid D$, and makes no uniqueness claim.

Two questions remain.
\begin{enumerate}
  \item \itemhead{Compatibility across primes}
  The commutation defect survives even with separate variables when both primes act in the same filtered frame (Corollary~\ref{cor:disjoint-vars}). Can one instead compare separate local frames so that the corresponding modifications commute geometrically?

  \item \itemhead{Periods and monodromy}
  The same unit $C_D$ gives both $\log C_D$ and $\log_p C_D$ (Propositions~\ref{prop:real-limit} and~\ref{prop:cusp-constants}). At bad primes, valuations enter through monodromy (Example~\ref{ex:kummer-2-16}). Can a single arithmetic space recover all three invariants even for a Kummer extension $[a]$ at $x=0$?
\end{enumerate}

\bibliographystyle{amsalpha}
\bibliography{references}

@article{AMTate,
  author  = {Asakura, Masanori and Miyatani, Kazuaki},
  title   = {Milnor {$K$}-theory, {$F$}-isocrystals and syntomic regulators},
  journal = {Journal of the Institute of Mathematics of Jussieu},
  volume  = {23},
  number  = {3},
  pages   = {1357--1415},
  year    = {2024},
  note    = {arXiv:2007.14255}
}

@article{LianYau,
  author  = {Lian, Bong H. and Yau, Shing-Tung},
  title   = {Arithmetic properties of mirror map and quantum coupling},
  journal = {Communications in Mathematical Physics},
  volume  = {176},
  number  = {1},
  pages   = {163--191},
  year    = {1996},
  note    = {arXiv:hep-th/9411234}
}

@book{Poonen,
  author    = {Poonen, Bjorn},
  title     = {Rational Points on Varieties},
  series    = {Graduate Studies in Mathematics},
  volume    = {186},
  publisher = {American Mathematical Society},
  address   = {Providence, RI},
  year      = {2017}
}

@article{AsakuraHagihara2026,
  author  = {Asakura, Masanori and Hagihara, Kei},
  title   = {Frobenius structure on hypergeometric equations, $p$-adic polygamma values and $p$-adic $L$-values},
  journal = {Tunisian Journal of Mathematics},
  volume  = {8},
  number  = {3},
  pages   = {453--496},
  year    = {2026},
  note    = {arXiv:2307.08940}
}

@misc{ALRCS2026,
  author        = {Ansch{\"u}tz, Johannes and Le Bras, Arthur-C{\'e}sar and Rodr{\'i}guez Camargo, Juan Esteban and Scholze, Peter},
  title         = {Rational analytic prismatization},
  year          = {2026},
  eprint        = {2610.27918},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

@article{BhattScholze2022,
  author  = {Bhatt, Bhargav and Scholze, Peter},
  title   = {Prisms and prismatic cohomology},
  journal = {Annals of Mathematics (2)},
  volume  = {196},
  number  = {3},
  pages   = {1135--1275},
  year    = {2022},
  note    = {arXiv:1905.08229}
}

@misc{BrinonConrad2009,
  author       = {Brinon, Olivier and Conrad, Brian},
  title        = {{CMI} Summer School Notes on $p$-adic {H}odge Theory},
  year         = {2009},
  howpublished = {Clay Mathematics Institute Summer School notes}
}

@book{FarguesFontaine2018,
  author    = {Fargues, Laurent and Fontaine, Jean-Marc},
  title     = {Courbes et fibr{\'e}s vectoriels en th{\'e}orie de {H}odge $p$-adique},
  series    = {Ast{\'e}risque},
  volume    = {406},
  publisher = {Soci{\'e}t{\'e} Math{\'e}matique de France},
  address   = {Paris},
  year      = {2018}
}

@article{DiVizio2002,
  author  = {Di Vizio, Lucia},
  title   = {Arithmetic theory of $q$-difference equations. The $q$-analogue of {G}rothendieck--{K}atz's conjecture on $p$-curvatures},
  journal = {Inventiones Mathematicae},
  volume  = {150},
  number  = {3},
  pages   = {517--578},
  year    = {2002}
}

@incollection{DiVizio2004,
  author    = {Di Vizio, Lucia},
  title     = {Introduction to $p$-adic $q$-difference equations (weak {F}robenius structure and transfer theorems)},
  booktitle = {Geometric Aspects of {D}work Theory, Vol.~{I}},
  publisher = {Walter de Gruyter},
  address   = {Berlin},
  pages     = {615--675},
  year      = {2004}
}

@misc{DLMF,
  key          = {DLMF},
  title        = {{NIST} Digital Library of Mathematical Functions},
  howpublished = {\url{https://dlmf.nist.gov/}},
  note         = {F.~W.~J. Olver et al., eds., Sections 15.8 and 19.5}
}

@article{Dwork1969,
  author  = {Dwork, Bernard},
  title   = {$p$-adic cycles},
  journal = {Publications Math{\'e}matiques de l'IH{\'E}S},
  volume  = {37},
  pages   = {27--115},
  year    = {1969}
}

@misc{GSWZ2024,
  author        = {Garoufalidis, Stavros and Scholze, Peter and Wheeler, Campbell and Zagier, Don},
  title         = {The {H}abiro ring of a number field},
  year          = {2024},
  eprint        = {2412.04241},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

@book{GasperRahman2004,
  author    = {Gasper, George and Rahman, Mizan},
  title     = {Basic Hypergeometric Series},
  edition   = {2nd},
  series    = {Encyclopedia of Mathematics and its Applications},
  volume    = {96},
  publisher = {Cambridge University Press},
  address   = {Cambridge},
  year      = {2004}
}

@article{GuoZudilin2019,
  author  = {Guo, Victor J. W. and Zudilin, Wadim},
  title   = {A $q$-microscope for supercongruences},
  journal = {Advances in Mathematics},
  volume  = {346},
  pages   = {329--358},
  year    = {2019},
  note    = {arXiv:1803.01830}
}

@incollection{Kedlaya2022,
  author    = {Kedlaya, Kiran S.},
  title     = {Frobenius structures on hypergeometric equations},
  booktitle = {Arithmetic, Geometry, Cryptography, and Coding Theory 2021},
  series    = {Contemporary Mathematics},
  volume    = {779},
  pages     = {133--158},
  publisher = {American Mathematical Society},
  address   = {Providence, RI},
  year      = {2022},
  note      = {arXiv:1912.13073}
}

@article{KrattenthalerRivoal2010,
  author  = {Krattenthaler, Christian and Rivoal, Tanguy},
  title   = {On the integrality of the {T}aylor coefficients of mirror maps},
  journal = {Duke Mathematical Journal},
  volume  = {151},
  number  = {2},
  pages   = {175--218},
  year    = {2010}
}

@article{Roques2008,
  author  = {Roques, Julien},
  title   = {Galois groups of the basic hypergeometric equations},
  journal = {Pacific Journal of Mathematics},
  volume  = {235},
  number  = {2},
  pages   = {303--322},
  year    = {2008},
  note    = {arXiv:0709.3275}
}

@article{Sauloy2000,
  author  = {Sauloy, Jacques},
  title   = {Syst{\`e}mes aux $q$-diff{\'e}rences singuliers r{\'e}guliers: classification, matrice de connexion et monodromie},
  journal = {Annales de l'Institut Fourier (Grenoble)},
  volume  = {50},
  number  = {4},
  pages   = {1021--1071},
  year    = {2000}
}

@article{Scholze2017,
  author  = {Scholze, Peter},
  title   = {Canonical $q$-deformations in arithmetic geometry},
  journal = {Annales de la Facult{\'e} des Sciences de Toulouse. Math{\'e}matiques (6)},
  volume  = {26},
  number  = {5},
  pages   = {1163--1192},
  year    = {2017},
  note    = {arXiv:1606.01796}
}

@misc{ScholzeCondensed,
  author       = {Scholze, Peter},
  title        = {Lectures on Condensed Mathematics},
  year         = {2019},
  howpublished = {Lecture notes, University of Bonn},
  note         = {Joint work with Dustin Clausen; available at \url{https://people.mpim-bonn.mpg.de/scholze/Condensed.pdf}}
}

@misc{ScholzeRealLL,
  author       = {Scholze, Peter},
  title        = {Geometrization of the Real Local {L}anglands Correspondence},
  year         = {2024},
  howpublished = {Working draft, MPIM Bonn},
  note         = {Available at \url{https://people.mpim-bonn.mpg.de/scholze/RealLocalLanglands.pdf}}
}

@misc{ScholzeAnalytic2026,
  author        = {Scholze, Peter},
  title         = {Lectures on Analytic Geometry},
  year          = {2026},
  eprint        = {2605.03655},
  archivePrefix = {arXiv},
  primaryClass  = {math.AG},
  note          = {Course notes from 2019/20, University of Bonn; joint work with Dustin Clausen}
}

@misc{Shirai2020,
  author        = {Shirai, Ryotaro},
  title         = {$q$-deformation with $(\varphi,\Gamma)$-structure of the de {R}ham cohomology of the {L}egendre family of elliptic curves},
  year          = {2020},
  eprint        = {2006.12310},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT},
  note          = {Version~1, 22 June 2020}
}

@misc{Wagner2025,
  author        = {Wagner, Ferdinand},
  title         = {$q$-{H}odge complexes over the {H}abiro ring},
  year          = {2025},
  eprint        = {2510.04782},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

\end{document}